\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Critical edges of Schrijver graphs},
  pdfauthor={Tejasvi Singh Tomar}
}

\newcommand{\SG}{\mathrm{SG}}
\newcommand{\KG}{\mathrm{KG}}
\newcommand{\QG}{\mathrm{QG}}
\newcommand{\XG}{\mathrm{XG}}
\newcommand{\LG}{\mathrm{LG}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\cl}[2]{#1\langle #2\rangle}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{claim}{Claim}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Critical edges of Schrijver graphs]{Critical edges of Schrijver graphs}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
A vertex of the Schrijver graph $\SG(n,k)$ is regular if, as a subset of the cycle $C_n$, it meets every three consecutive elements. Simonyi and Tardos proved that every edge joining two regular vertices is colour-critical, and asked whether every edge incident to a regular vertex is critical. We answer this question in the affirmative. Simonyi and Tardos also conjectured that for each fixed $d$ there is a threshold $k_d$ such that, for $k>k_d$, an edge of $\SG(2k+d,k)$ is critical if and only if the elements of its two ends alternate along $C_{2k+d}$. We prove this for $d=3$ with no restriction on $k$, and for $d=4$ with the best possible threshold $k_4=2$. We then prove a contraction lemma: deleting two suitable consecutive elements of $C_n$ gives a homomorphism $\SG(n,k)\to\SG(n-2,k-1)$ under which a given edge is the only edge mapped onto its image. As a consequence, an interlacing edge stays critical when a run of consecutive elements of the union of its two ends is lengthened by two, and for each $d$ and each candidate threshold the conjecture becomes a finite computation. Carrying it out by computer for $d=5,6,7$, we find in each case the best possible threshold $k_d=\lfloor d/2\rfloor$, and for $d=8$ and $d=9$ we obtain $k_8\le4$ and $k_9\le5$. For every $d$, the colouring used for regular vertices also works for an interlacing edge when a component of the union of its two ends has at least $d+2$ elements and no two elements outside the two ends are consecutive; so the conjecture holds for such edges once $k>d(d+1)/2$. We also prove the conjecture of Kaiser and Stehl\'ik that their projective quadrangulations $\QG(n,k)\subseteq\SG(n,k)$ are edge-critical. We show that $\QG(n,k)$ coincides with their almost-interlacing graph $\XG(n,k)$, which also gives a direct description of $\QG(n,k)$, and we give a short inductive proof that $\XG(n,k)$ is edge-critical and a direct proof that its chromatic number is $n-2k+2$. Finally, we describe another spanning subgraph of $\SG(n,k)$ with chromatic number $n-2k+2$, in which two disjoint sets are adjacent only if the order of the elements of their union has a certain form. It has as many edges as $\XG(n,k)$, and it gives an ordered version of Schrijver's theorem; for $k=2$ this is a theorem of Bar\'at, Gy\'arf\'as and T\'oth. For $k\le3$ this graph is edge-critical, too; for $k=3$ the proof is computer-assisted.
\end{abstract}

\maketitle

\section{Introduction}

For integers $n\ge 2k\ge 2$, the Schrijver graph $\SG(n,k)$ has as vertices the $k$-subsets of $[n]=\{1,\dots,n\}$ that contain no two cyclically consecutive elements, that is, the independent $k$-sets of the cycle $C_n$ on $[n]$; two vertices are adjacent when they are disjoint. Schrijver~\cite{Schrijver} showed that $\SG(n,k)$ is a vertex-critical subgraph of the Kneser graph $\KG(n,k)$ with the same chromatic number $n-2k+2$, found by Lov\'asz~\cite{Lovasz}. Unless stated otherwise, $n=2k+d$ with $d\ge 1$, so $\chi(\SG(n,k))=d+2$. For $S\subseteq[n]$ we write $C_n[S]$ for the subgraph of $C_n$ induced by $S$.

An edge $e$ of a graph $G$ is \emph{critical} if $\chi(G-e)<\chi(G)$. The critical edges of Schrijver graphs were studied by Simonyi and Tardos~\cite{ST20}. Call an edge $XY$ of $\SG(n,k)$ \emph{interlacing} if the elements of $X$ and $Y$ alternate along $C_n$~\cite[Section~4]{ST20}. They showed that no non-interlacing edge is critical~\cite[Theorem~20]{ST20} and that an edge of the $4$-chromatic graph $\SG(2k+2,k)$ is critical if and only if it is interlacing~\cite[Theorem~24]{ST20}, while for $n\ge 8$ some interlacing edges of $\SG(n,2)$ are not critical~\cite[Theorem~26]{ST20}. A vertex $V$ of $\SG(n,k)$ is \emph{regular} if it meets every three cyclically consecutive elements of $C_n$~\cite[Definition~9]{ST20}. For fixed $d\ge 2$, all but $\Theta(k^{d-1})$ of the $\Theta(k^d)$ vertices of $\SG(2k+d,k)$ are regular~\cite[remark after Definition~9]{ST20}, and all edges incident to a regular vertex are interlacing~\cite[Proposition~22]{ST20}. Simonyi and Tardos proved that every edge joining two regular vertices is critical~\cite[Theorem~23]{ST20} and asked:

\begin{quote}
\textbf{Problem}~\cite[Problem~1]{ST20}. Are all edges incident to a regular vertex in a Schrijver graph critical?
\end{quote}

They also conjectured that for every $d$ and all sufficiently large $k$, all interlacing edges of $\SG(2k+d,k)$ are critical~\cite[Conjecture~1]{ST20}. Kaiser and Stehl\'ik~\cite{KS1,KS2} constructed $(n-2k+2)$-chromatic edge-critical subgraphs of $\SG(n,k)$; an edge that is critical in such a subgraph need not be critical in $\SG(n,k)$.

Some cases of the problem follow from~\cite{ST20}. Regular vertices exist only when $n\le 3k$, that is, $d\le k$. For $d=0$ the graph $\SG(2k,k)$ is a single edge, and for $d=1$ the graph $\SG(2k+1,k)$ is the odd cycle $C_{2k+1}$, so every edge is critical. For $d=2$ the answer is positive by~\cite[Theorem~24 and Proposition~22]{ST20}. Moreover~\cite[Proposition~21]{ST20} shows, without any regularity assumption, that $VW$ is critical whenever $C_n[V\cup W]$ is connected or consists of two paths with an odd number of vertices each. We answer the problem in the affirmative in general; the new cases are the edges $VW$ with $V$ regular, $W$ not regular and $3\le d\le k$ that are not covered by~\cite[Proposition~21]{ST20}. We know of no other work on the problem.

\begin{theorem}\label{thm:main}
Let $V$ be a regular vertex of $\SG(n,k)$. Then every edge $VW$ of $\SG(n,k)$ is critical.
\end{theorem}

To show that $VW$ is critical one has to $(d+1)$-colour $\SG(n,k)$ so that $VW$ is the only monochromatic edge. Simonyi and Tardos start from a \emph{basic colouring} for $VW$~\cite[Definition~8]{ST20}: the colours are the $d$ elements of $D=[n]\setminus(V\cup W)$ and one special colour, a vertex $U$ that meets $D$ receives an element of $U\cap D$, and every other vertex receives the special colour. In the proof of~\cite[Theorem~23]{ST20} the vertex $U$ receives $\max(U\cap D)$, and one end of each monochromatic edge other than $VW$ is recoloured with a suitable element of $D$. Regularity of both ends (in particular, the fact that any two elements of $D$ are at distance at least $3$ on $C_n$) is used to show that the recoloured vertices create no new monochromatic edges. When $W$ is not regular this can fail, and relabelling does not always help (Section~\ref{sec:remarks}). We keep their choice of the recoloured vertices and their colours, and let every vertex $U$ that meets $D$ take the largest element of $U\cap D$ that does not clash with a recoloured vertex. The heart of the proof is Lemma~\ref{lem:key}, which shows that such an element always exists.

For $d=3$, by~\cite[Theorem~20]{ST20} and Theorem~\ref{thm:main} it remains to show that every interlacing edge whose ends are both non-regular is critical, and this can be done directly (Section~\ref{sec:five}). This gives the analogue of~\cite[Theorem~24]{ST20} for $d=3$ and settles the case $d=3$ of~\cite[Conjecture~1]{ST20}, with no restriction on $k$.

\begin{theorem}\label{thm:five}
For every $k\ge 1$, an edge of the $5$-chromatic Schrijver graph $\SG(2k+3,k)$ is critical if and only if it is interlacing.
\end{theorem}

Some restriction on $k$ is needed in~\cite[Conjecture~1]{ST20} for every $d\ge4$: by~\cite[Theorem~26]{ST20}, the interlacing edge of $\SG(d+4,2)$ joining $\{1,5\}$ and $\{3,7\}$ is not critical. For $d=4$ we show that $k\ge3$ suffices. Here basic colourings are not always enough (Section~\ref{sec:remarks}); in Section~\ref{sec:six} we extend the argument of Section~\ref{sec:five} to several special edges, and in one configuration we put a vertex that meets $D$ into the special colour class.

\begin{theorem}\label{thm:six}
For every $k\ge 3$, an edge of the $6$-chromatic Schrijver graph $\SG(2k+4,k)$ is critical if and only if it is interlacing.
\end{theorem}

So the case $d=4$ of~\cite[Conjecture~1]{ST20} holds with threshold $k_4=2$, and this is best possible: by~\cite[Theorem~26]{ST20} the statement fails for $k=2$. (It holds for $k=1$, as $\SG(6,1)=K_6$.)

For larger $d$ our main tool is a contraction lemma (Section~\ref{sec:contract}). For an edge $VW$, the components of $C_n[V\cup W]$ are paths whose elements alternate between $V$ and $W$. If $x,x+2\in V$ and $x+1\in W$, then deleting $x$ and $x+1$ from $C_n$ gives a homomorphism $\SG(n,k)\to\SG(n-2,k-1)$ under which $VW$ is the only edge mapped onto the edge $(V\setminus\{x\})(W\setminus\{x+1\})$ (Lemma~\ref{lem:contract}). Homomorphisms $\SG(n,k)\to\SG(n-2,k-1)$ that delete one element of every vertex are known. Kaiser and Stehl\'ik delete the element $1$ if it is present and the largest element otherwise, followed by the shift $i\mapsto i-1$~\cite[Section~3]{KS17}, and Alm\'asi and Simonyi delete the largest element~\cite[proof of Theorem~7]{AS25}. For the analogous homomorphisms $\KG(n,k)\to\KG(n-2,k-1)$ see~\cite{Stahl} and~\cite[Proposition~6.26]{HN}. The new point is the choice of the deleted element, which makes the preimage of the edge unique. Hence criticality of an interlacing edge is preserved when a component of $C_n[V\cup W]$ is lengthened by two (Corollary~\ref{cor:mono}), and for each $d$ the conjecture with a given threshold becomes a finite check (Corollary~\ref{cor:level}). We carry this out for $5\le d\le 9$ (Section~\ref{sec:seven}).

\begin{theorem}\label{thm:seven}
\begin{enumerate}
\item[(i)] Let $d\in\{5,6,7,8\}$. For every $k>\lfloor d/2\rfloor$, an edge of $\SG(2k+d,k)$ is critical if and only if it is interlacing.
\item[(ii)] Let $d\in\{5,6,7\}$. For $k=\lfloor d/2\rfloor$ some interlacing edge of $\SG(2k+d,k)$ is not critical.
\item[(iii)] For every $k\ge6$, an edge of $\SG(2k+9,k)$ is critical if and only if it is interlacing. An interlacing edge $VW$ of $\SG(19,5)$ is critical if $[19]\setminus(V\cup W)$ contains two cyclically consecutive elements.
\end{enumerate}
\end{theorem}

The proof is computer-assisted. Every positive case is reduced, by Corollaries~\ref{cor:mono} and~\ref{cor:level} and Theorem~\ref{thm:main}, to finitely many explicit colourings, each checked on every edge. The negative cases for $d=6,7$ are unsatisfiable SAT instances whose LRAT proofs were checked, and the negative case for $d=5$ is~\cite[Theorem~26]{ST20}. The colourings, the instances, and scripts that regenerate and check the proofs are in the ancillary files. Together with Theorem~\ref{thm:six} and~\cite[Theorem~26]{ST20}, this gives the best possible threshold $k_d=\lfloor d/2\rfloor$ in~\cite[Conjecture~1]{ST20} for $4\le d\le 7$, and the bounds $k_8\le4$ and $k_9\le5$. For $d=8$ it remains open whether some interlacing edge of $\SG(16,4)$ is not critical. For $d=9$ and $k=5$ the theorem leaves open the edges for which no two elements of $D$ are consecutive; these form a single shape, and we do not know whether its edges are critical. We discuss the thresholds for larger $d$ in Section~\ref{sec:remarks}.

Regularity is not the only way to make the colouring of Section~\ref{sec:colouring} work. If $VW$ is interlacing, no two elements of $D$ are consecutive and some component of $C_n[V\cup W]$ has at least $d+2$ elements, then $VW$ is critical (Theorem~\ref{thm:long} in Section~\ref{sec:proof}); Theorem~\ref{thm:runwalk} allows some long runs of $D$ as well. Consequently, for every $d$, every interlacing edge of $\SG(2k+d,k)$ without two consecutive elements of $D$ is critical once $k>d(d+1)/2$ (Corollary~\ref{cor:long}). This gives~\cite[Conjecture~1]{ST20} for these edges, uniformly in $d$; for $2\le d\le9$ they are already covered by Theorems~\ref{thm:five}--\ref{thm:seven} and~\cite[Theorem~24]{ST20} (and for $d=1$ trivially), and Theorems~\ref{thm:long} and~\ref{thm:runwalk} give new critical edges only for $d\ge10$ (Section~\ref{sec:proof}).

We also settle a conjecture of Kaiser and Stehl\'ik on edge-critical subgraphs. In~\cite{KS17} they built, for every $n>2k$, an antisymmetric $2$-coloured triangulation $\mathrm{QK}(n,k)$ of the sphere $S^{n-2k}$, whose vertices are labelled by the vertices of $\SG(n,k)$ (antipodal vertices carry the same label and opposite colours), and showed that the graph $\QG(n,k)$ formed by its black--white edges, with antipodal vertices identified, is a spanning subgraph of $\SG(n,k)$ that quadrangulates the projective space $\RP^{n-2k}$; hence $\chi(\QG(n,k))=n-2k+2$~\cite[Theorem~1]{KS17}. The construction is recursive. Kaiser and Stehl\'ik asked for a direct description of $\QG(n,k)$ and conjectured that $\QG(n,k)$ is edge-critical for all $k\ge1$ and $n\ge2k+1$~\cite[Section~5]{KS17}; they noted that the conjecture holds for $n=2k+1$, where $\QG(n,k)$ is an odd cycle, and, by a result of Gimbel and Thomassen~\cite{GT97}, for $n=2k+2$, and it is trivial for $k=1$. In~\cite{KS2} they introduced the subgraph $\XG(n,k)$ of $\SG(n,k)$ formed by the almost-interlacing edges; \cite[Theorem~1.1]{KS2} states that $\chi(\XG(n,k))=n-2k+2$ and that $\XG(n,k)$ is edge-critical. They also announced a forthcoming paper relating $\XG(n,k)$ to the graphs of~\cite{KS17} and showing that $\XG(n,k)$ is a quadrangulation of $\RP^{n-2k}$; for $k=2$ the latter statement, that $\XG(n,2)$ quadrangulates $\RP^{n-4}$, was also announced in~\cite{KSowr}. To our knowledge, no proof of these statements has appeared.

\begin{theorem}\label{thm:qgxg}
For all $k\ge1$ and $n\ge2k+1$, $\QG(n,k)=\XG(n,k)$. In particular, $\QG(n,k)$ is edge-critical, two vertices of $\QG(n,k)$ are adjacent if and only if they form an almost-interlacing pair, and $\XG(n,k)$ is a quadrangulation of $\RP^{n-2k}$.
\end{theorem}

The proof is in Section~\ref{sec:qgxg}. We show by induction along the construction of~\cite{KS17} that $\QG(n,k)$ and $\XG(n,k)$ have the same edges. We also prove, by a short induction on $n$, that every edge of $\XG(n,k)$ is critical (cf.~\cite[Theorem~1.1]{KS2}). Version~5 of this note deduced Theorem~\ref{thm:qgxg} from~\cite[Theorem~1.1]{KS2}; the present proof does not use that theorem. The quadrangulation property is that of~\cite[Theorem~1]{KS17}. For the lower bound for the chromatic number, which was proved in~\cite{KS17} and~\cite{KS2}, we also give a direct proof (Proposition~\ref{prop:lower}).

Finally, we consider another spanning subgraph of $\SG(n,k)$ with chromatic number $n-2k+2$, whose definition uses only the order of the elements of $[n]$. For disjoint $k$-subsets $A$ and $B$ of $[n]$ with $\min A<\min B$ we write $A\to B$ if, in the increasing order of $A\cup B$, no two elements of $B$ are neighbours before the last element of $A$. Let $\LG(n,k)$ be the spanning subgraph of $\SG(n,k)$ in which $A$ and $B$ are adjacent if $A\to B$ or $B\to A$.

\begin{theorem}\label{thm:ordered}
For all $n\ge2k\ge2$ the chromatic number of $\LG(n,k)$ is $n-2k+2$. If $n$ is even, then the circular chromatic number of $\LG(n,k)$ is also $n-2k+2$.
\end{theorem}

For $k=2$ the first statement is~\cite[Lemma~3.7]{BGT} of Bar\'at, Gy\'arf\'as and T\'oth, who proved it by induction. They used it to show~\cite[Theorem~2.11]{BGT} that every colouring of the edges of an ordered complete graph on $t+3$ vertices with $t$ colours contains two disjoint edges of the same colour that are not nested. Theorem~\ref{thm:ordered} gives this for larger sets.

\begin{corollary}\label{cor:ramsey}
Let $k,t\ge1$. If the $k$-subsets of an ordered set with $t+2k-1$ elements are coloured with $t$ colours, then there are disjoint sets $A$ and $B$ of the same colour with $A\to B$.
\end{corollary}

Indeed, for $n=t+2k-1$ the graph $\LG(n,k)$ has chromatic number $t+1$. The number $t+2k-1$ is best possible even if we only ask for two disjoint sets of the same colour, because the $k$-subsets of a set with $t+2k-2$ elements can be coloured with $t$ colours such that disjoint sets have different colours.

The proof of Theorem~\ref{thm:ordered} is in Section~\ref{sec:ordered}. It uses the lemmas of Tucker and Fan and a labelling of sign vectors that is close to known ones; for $\KG(n,k)$ and $\SG(n,k)$ the second statement is due to Meunier~\cite{Meunier05} and to Simonyi and Tardos~\cite{ST06}. We also show that $\LG(n,k)$ and $\XG(n,k)$ have the same number of edges and that their common edges are exactly the interlacing ones (Proposition~\ref{prop:lgxg}). For $k\le3$ every edge of $\LG(n,k)$ is critical (Propositions~\ref{prop:lgpairs} and~\ref{prop:lgtriples}); the proof for $k=3$ is computer-assisted. This does not hold for all $k$: by computer we found that for $n\le12$ all edges of $\LG(n,k)$ are critical, except one edge of $\LG(12,4)$.

\section{Structure of an edge at a regular vertex}\label{sec:structure}

Fix an edge $VW$ of $\SG(n,k)$ with $V$ regular. Rotating $[n]$, we may assume $1\in V$. Let $D=[n]\setminus(V\cup W)$, so $|D|=d$. For $x\in[n]$, $x-1$ and $x+1$ denote the neighbours of $x$ on $C_n$ (so $1-1=n$ and $n+1=1$). Intervals $[a,b]$ and the words smallest, largest, before and after refer to the usual order of $[n]$.

The $n-k$ elements outside $V$ fall into $k$ \emph{gaps}, the maximal runs of consecutive elements between cyclically consecutive elements of $V$. Each gap has at least one element, and at most two because $V$ is regular. The gap sizes add up to $n-k=k+d$, so exactly $d$ gaps have two elements. As $W$ is an independent $k$-set disjoint from $V$, it contains exactly one element of each gap. This gives the following facts.

\begin{enumerate}
\item[(S1)] $D$ consists of exactly one element of each gap of size two. Each $c\in D$ has one neighbour in $V$ and one in $W$; the latter is its \emph{gap partner}, the other element of its gap. We say $c$ has \emph{type A} if $c-1\in W$ and $c+1\in V$, and \emph{type B} if $c-1\in V$ and $c+1\in W$.
\item[(S2)] Each gap contains at most one element of $D$; in particular no two elements of $D$ are adjacent.
\item[(S3)] The components of $C_n[V\cup W]=C_n-D$ are paths along which the elements alternate between $V$ and $W$. For such a component $P$ let $\sigma(P)=|W\cap P|-|V\cap P|\in\{-1,0,1\}$.
\item[(S4)] Each component of $C_n[V\cup D]$ is a single element of $V$, an edge $\{v,c\}$ with $c\in D$ and $v$ its neighbour in $V$, or a path $c,v,c'$ with $v\in V$, $c=v-1$ of type A and $c'=v+1$ of type B. In the last case $\{v\}$ is a component of $C_n[V\cup W]$, and we call $v$ a \emph{singleton}.
\item[(S5)] Each component of $C_n[W\cup D]$ is a single element of $W$ or an edge $\{w,c\}$ with $c\in D$ and $w$ its gap partner.
\end{enumerate}

In particular $W$ is regular if and only if there is no singleton. Let $P_0$ be the component of $C_n[V\cup W]$ that contains $1$. Every other component is an interval contained in $[2,n]$.

A vertex of $\SG(n,k)$ is \emph{special} if it is contained in $V\cup W$. If $X$ and $Y$ are disjoint special vertices, then $X\cup Y=V\cup W$, and we call $\{X,Y\}$ a \emph{special edge}. These are exactly the vertices that receive the special colour, and the monochromatic edges, in any basic colouring for $VW$~\cite[Proposition~21(1)]{ST20}. By (S3), for every component $P$ of $C_n[V\cup W]$ either $X\cap P=V\cap P$ and $Y\cap P=W\cap P$, or the other way round. A special vertex lies in at most one special edge, since the other end is its complement in $V\cup W$.

Let $e=\{X,Y\}\ne\{V,W\}$ be a special edge, named so that $1\in X$; then $X\cap P_0=V\cap P_0$. Call a component $P$ \emph{flipped} (for $e$) if $X\cap P=W\cap P$, and let $F_e$ be the set of flipped components. Then $P_0\notin F_e$, and $F_e\ne\emptyset$ because $X\ne V$. Let $Q_e$ be the flipped component with the smallest minimum and put
\[
c_e=\min(Q_e)-1,\qquad Z_e=\begin{cases}X&\text{if $c_e$ has type A,}\\ Y&\text{if $c_e$ has type B.}\end{cases}
\]
Since $Q_e$ is a maximal run of $V\cup W$ and $\min(Q_e)\ge 2$, we have $c_e\in D$, and $c_e$ has type A if and only if $\min(Q_e)\in V$. This is the recolouring used in the proof of~\cite[Theorem~23]{ST20}: if $a=\min(X\setminus V)$ and $b=\min(Y\setminus W)$, then $b=\min(Q_e)<a$ when $\min(Q_e)\in V$, and $a=\min(Q_e)<b$ when $\min(Q_e)\in W$; Simonyi and Tardos recolour $X$ with $b-1$ in the first case and $Y$ with $a-1$ in the second.

\begin{lemma}\label{lem:props}
For every special edge $e\ne\{V,W\}$:
\begin{enumerate}
\item[(P1)] If $c_e$ has type A, then $Z_e\cap([1,c_e)\cup P_0)=V\cap([1,c_e)\cup P_0)$, and on each component $P$ we have $Z_e\cap P=W\cap P$ if $P\in F_e$ and $Z_e\cap P=V\cap P$ otherwise. If $c_e$ has type B, the same holds with $V$ and $W$ exchanged.
\item[(P2)] $\sum_{P\in F_e}\sigma(P)=0$.
\item[(P3)] Every flipped component lies in $(c_e,n]$, and $Q_e$ starts at $c_e+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The components that meet $[1,c_e)$ are $P_0$ and the components between $P_0$ and $Q_e$; none of them is flipped. Hence $X$ agrees with $V$ and $Y$ agrees with $W$ on all of them, which gives (P1) together with the definition of $F_e$. (P3) holds by the choice of $Q_e$. For (P2), $|X|=|V|+\sum_{P\in F_e}\sigma(P)$ and $|X|=|V|=k$.
\end{proof}

\begin{example}\label{ex:sg93}
In $\SG(9,3)$ let $V=\{1,4,7\}$ and $W=\{2,6,9\}$. Then $D=\{3,5,8\}$, where $3$ has type A and $5$, $8$ have type B. The components of $C_9[V\cup W]$ are $P_0=\{9,1,2\}$, $\{4\}$ and $\{6,7\}$, with $\sigma=1,-1,0$, and $4$ is a singleton. The only special edge other than $\{V,W\}$ is $e=\{X,Y\}$ with $X=\{1,4,6\}$ and $Y=\{2,7,9\}$; here $F_e=\{\{6,7\}\}$, $Q_e=\{6,7\}$, $c_e=5$ has type B, and $Z_e=Y$.
\end{example}

\section{The colouring}\label{sec:colouring}

We use the $d$ elements of $D$ and one more colour $s$ as colours, and define $f$ as follows.
\begin{itemize}
\item $f(Z_e)=c_e$ for every special edge $e\ne\{V,W\}$;
\item $f(U)=s$ for every other special vertex $U$;
\item if $U\cap D\ne\emptyset$, call $c\in U\cap D$ \emph{blocked for $U$} if $c=c_e$ and $Z_e\cap U=\emptyset$ for some special edge $e\ne\{V,W\}$, and let $f(U)$ be the largest element of $U\cap D$ that is not blocked for $U$.
\end{itemize}
The first item is consistent because each special vertex lies in at most one special edge. Since $Z_e\notin\{V,W\}$, we have $f(V)=f(W)=s$.

\begin{lemma}\label{lem:key}
If $U\cap D\ne\emptyset$, then some element of $U\cap D$ is not blocked for $U$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main}, assuming Lemma~\ref{lem:key}]
By Lemma~\ref{lem:key}, $f$ is well defined and uses $d+1$ colours. Two disjoint special vertices form a special edge $e$; if $e\ne\{V,W\}$, then one of them is $Z_e$, whose colour is not $s$. So $VW$ is the only edge inside the colour class $s$. Now let $c\in D$. The vertices $U$ with $U\cap D\ne\emptyset$ and $f(U)=c$ all contain $c$. Two vertices $Z_e$ and $Z_{e'}$ with $e\ne e'$ are not disjoint, since otherwise $\{Z_e,Z_{e'}\}$ would be a special edge, and as each special vertex lies in at most one special edge, $e=e'$. Finally, if $f(Z_e)=c=f(U)$ with $U\cap D\ne\emptyset$, then $c$ is not blocked for $U$, so $Z_e\cap U\ne\emptyset$. Hence $f$ is a proper $(d+1)$-colouring of $\SG(n,k)-VW$. As $\chi(\SG(n,k))=d+2$, the edge $VW$ is critical.
\end{proof}

\section{Proof of Lemma~\ref{lem:key}}\label{sec:proof}

Suppose that every element of $U\cap D$ is blocked for $U$. For each $c\in U\cap D$ fix a special edge $e(c)$ with $c_{e(c)}=c$ and $Z_{e(c)}\cap U=\emptyset$. Let $c_1=\max(U\cap D)$, $e=e(c_1)$, $Z=Z_e$ and $Q=Q_e$. By (P3), $Q$ starts at $c_1+1$, the flipped components lie in $(c_1,n]$, and the components meeting $(c_1,n]$ are $Q$, the components after $Q$ (all contained in $(c_1,n]$) and possibly $P_0$. Moreover $U$ has no element of $D$ in $(c_1,n]$.

\begin{claim}\label{cl:typeB}
$c_1$ has type B.
\end{claim}

\begin{proof}
Suppose that $c_1$ has type A. By (P1), $Z$ contains $V\cap([1,c_1)\cup P_0)$, so $U$ contains no element of $V$ in $[1,c_1)\cup P_0$.

First, $U\cap[1,c_1]\subseteq W\cup D$. Every $c\in D\cap[1,c_1]$ has its gap partner $w$ in $[1,c_1]$: if $c$ has type A, then $w=c-1\ge 1$ (as $1\in V$); if $c$ has type B, then $c\ne c_1$ (as $c_1$ has type A), so $w=c+1\le c_1$. By (S5) these gap partners are distinct, and $U$ contains at most one element of each pair $\{c,w\}$. Hence $|U\cap[1,c_1]|\le|W\cap[1,c_1]|$.

Next, on $Q$ we have $Z\cap Q=W\cap Q$, so $U\cap Q\subseteq V\cap Q$; moreover $c_1+1=\min(Q)\in V$ is adjacent to $c_1\in U$. Thus $|U\cap Q|\le|V\cap Q|-1=|W\cap Q|-\sigma(Q)-1$. For a flipped $P\ne Q$ we get $|U\cap P|\le|V\cap P|=|W\cap P|-\sigma(P)$, for an unflipped $P\ne P_0$ in $(c_1,n]$ we get $U\cap P\subseteq W\cap P$, and $U\cap P_0\cap(c_1,n]\subseteq W$. Adding up and using (P2), $|U\cap(c_1,n]|\le|W\cap(c_1,n]|-1$. So $|U|\le|W|-1=k-1$, a contradiction.
\end{proof}

So $c_1$ has type B, and by (P1) $U$ contains no element of $W$ in $[1,c_1)\cup P_0$.

\begin{claim}\label{cl:right}
$|U\cap(c_1,n]|\le|V\cap(c_1,n]|-1$.
\end{claim}

\begin{proof}
Recall that $U$ has no element of $D$ in $(c_1,n]$. Now $Z\cap Q=V\cap Q$, so $U\cap Q\subseteq W\cap Q$, and $c_1+1=\min(Q)\in W$ is excluded; hence $|U\cap Q|\le|W\cap Q|-1=|V\cap Q|+\sigma(Q)-1$. For a flipped $P\ne Q$, $|U\cap P|\le|W\cap P|=|V\cap P|+\sigma(P)$; for an unflipped $P\ne P_0$ in $(c_1,n]$, $U\cap P\subseteq V\cap P$; and $U\cap P_0\cap(c_1,n]\subseteq V$. Add up and use (P2).
\end{proof}

For an interval $I$ let $t(I)$ be the number of singletons $v$ with $v-1,v+1\in U\cap I$.

\begin{claim}\label{cl:left}
Let $1\le a<c_1$, where $a$ is not an element of $D$ of type B, and let $I=[a,c_1]$. Then $|U\cap I|\le|V\cap I|+t(I)$.
\end{claim}

\begin{proof}
We have $U\cap I\subseteq V\cup D$. Every $c\in D\cap I$ has its neighbour in $V$ inside $I$: for type A this neighbour is $c+1\le c_1$, since $c\ne c_1$ (as $c_1$ has type B); for type B it is $c-1\ge a$, because $c\ne a$. Split $(V\cup D)\cap I$ along the components $K$ of $C_n[V\cup D]$ described in (S4). Each piece $K\cap I$ contains at most $|V\cap K\cap I|$ elements of $U$, plus one when $K=\{v-1,v,v+1\}\subseteq I$ with $v$ a singleton and $v\pm1\in U$. (A component $K$ can stick out of $I$ only on the left, since $c_1+1\in W$. Then $a\in K$, so $a\in V$ because $a$ is not of type~B, and $K\cap I$ is $\{a\}$ or $\{a,a+1\}$ with $a$ a singleton; it contains at most one element of $U$.)
\end{proof}

By Claims~\ref{cl:right} and~\ref{cl:left} with $a=1$,
\[
k=|U|\le|V\cap[1,c_1]|+t([1,c_1])+|V\cap(c_1,n]|-1=k-1+t([1,c_1]),
\]
so there is a singleton $v$ with $v-1,v+1\in U\cap[1,c_1]$. Let $v^*$ be the largest one and $c^*=v^*-1$, an element of $D$ of type A with $c^*<c_1$. Since $c^*$ is blocked for $U$, the vertex $Z_{e(c^*)}$ is disjoint from $U$, and (P1) shows that $U$ contains no element of $V$ in $[1,c^*)$. Together with the absence of elements of $W$ in $[1,c_1)$, we get $U\cap[1,c^*)\subseteq D$.

\begin{claim}\label{cl:count}
$|D\cap[1,c^*)|\le|V\cap[1,c^*)|-1$.
\end{claim}

\begin{proof}
Map $c\in D\cap[1,c^*)$ to $\pi(c)$, the largest element of $V$ below $c$; it exists since $1\in V$. The element $\pi(c)$ precedes the gap containing $c$, so $\pi$ is injective by (S2). Since $c^*$ has type A, its gap is $\{c^*-1,c^*\}$ and $c^*-2\in V$; if $\pi(c)=c^*-2$, then $c$ lies in this gap and $c=c^*$. So $\pi$ maps $D\cap[1,c^*)$ into $V\cap[1,c^*)\setminus\{c^*-2\}$.
\end{proof}

Now $|U\cap[1,c^*)|\le|D\cap[1,c^*)|\le|V\cap[1,c^*)|-1$. Claim~\ref{cl:left} with $a=c^*$ gives $|U\cap[c^*,c_1]|\le|V\cap[c^*,c_1]|+1$, since $v^*$ is the only singleton counted by $t([c^*,c_1])$. Together with Claim~\ref{cl:right},
\[
|U|\le\bigl(|V\cap[1,c^*)|-1\bigr)+\bigl(|V\cap[c^*,c_1]|+1\bigr)+\bigl(|V\cap(c_1,n]|-1\bigr)=k-1,
\]
a contradiction. This proves Lemma~\ref{lem:key} and Theorem~\ref{thm:main}.

\begin{remark}\label{rem:max}
Claims~\ref{cl:typeB}--\ref{cl:left} and the inequality after them use only that $c_1=\max(U\cap D)$ is blocked. So if $\max(U\cap D)$ is blocked for $U$, then $U$ contains both neighbours of some singleton.
\end{remark}

\subsection*{A long component instead of a regular vertex}
For an interlacing edge, regularity of $V$ can be replaced by a long component of $C_n[V\cup W]$ when no two elements of $D$ are consecutive.

\begin{theorem}\label{thm:long}
Let $VW$ be an interlacing edge of $\SG(n,k)$ such that no two elements of $D=[n]\setminus(V\cup W)$ are cyclically consecutive and some component of $C_n[V\cup W]$ has at least $d+2$ elements. Then $VW$ is critical.
\end{theorem}

\begin{corollary}\label{cor:long}
For every $d\ge1$ and every $k>d(d+1)/2$, every interlacing edge $VW$ of $\SG(2k+d,k)$ such that no two elements of $D$ are cyclically consecutive is critical.
\end{corollary}

\begin{proof}
The runs of $D$ have length one, so $C_n[V\cup W]$ has $d$ components, with $2k$ elements in total. As $2k>d(d+1)$, one of them has at least $d+2$ elements, and Theorem~\ref{thm:long} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:long}]
Rotate $[n]$ so that a component with $t\ge d+2$ elements is $P_0=[1,t]$, and exchange the names of $V$ and $W$ if necessary so that $1\in V$. As $VW$ is interlacing and no two elements of $D$ are consecutive, each $c\in D$ has one neighbour in $V$ and one in $W$, and we define types A and B as in (S1). The definitions of special edges, $F_e$, $Q_e$, $c_e$ and $Z_e$ in Section~\ref{sec:structure}, Lemma~\ref{lem:props}, and the proof of Theorem~\ref{thm:main} from Lemma~\ref{lem:key} do not use regularity. It therefore suffices to prove Lemma~\ref{lem:key} for $VW$. Suppose that every element of $U\cap D$ is blocked for $U$, and choose $e(c)$ as in Section~\ref{sec:proof}.

First, $U$ meets $P_0$. Otherwise $U$ is an independent set of the path induced by $[t+1,n]$, which has $n-t=2k+d-t\le 2k-2$ vertices, so $|U|\le k-1$.

Next, all elements of $U\cap D$ have the same type. Indeed, if some $c\in U\cap D$ has type A, then $Z_{e(c)}$ contains $V\cap P_0$ by (P1), so $U$ misses $V\cap P_0$; similarly, an element of type B gives that $U$ misses $W\cap P_0$; and $U$ meets $P_0$.

Suppose that all elements of $U\cap D$ have type A; the case of type B is treated at the end. Let $c_1=\max(U\cap D)$ and $e=e(c_1)=\{X,Y\}$ with $1\in X$, so that $Z_e=X$ and $Q_e$ starts at $c_1+1$. As $U\cap X=\emptyset$ and $|U|=|Y|=k$, we have $U\setminus D\subseteq Y$ and $|U\cap D|=|Y\setminus U|$. By (P1), $Y$ agrees with $W$ on $[1,c_1)$. For $c\in U\cap D$ the element $c-1$ lies in $W\cap[1,c_1)$, as $c$ has type A, so $c-1\in Y\setminus U$. Thus $c\mapsto c-1$ is an injective map from $U\cap D$ into $Y\setminus U$. Its image misses $c_1+1=\min(Q_e)$, which lies in $V$, hence in $Y$ as $Q_e$ is flipped, and not in $U$ as it is adjacent to $c_1$. Hence $|Y\setminus U|\ge|U\cap D|+1$, a contradiction. The case of type B is the same with $V$ and $W$, and $X$ and $Y$, exchanged: then $U\setminus D\subseteq X$, the map $c\mapsto c-1$ goes into $(V\cap[1,c_1))\setminus U$, and $\min(Q_e)\in W\cap X$ is missed.
\end{proof}

The hypothesis $|P_0|\ge d+2$ is used only to show that $U$ meets $P_0$, and hence that all elements of $U\cap D$ have the same type, so that $c\mapsto c-1$ maps $U\cap D$ into $Y\setminus U$. For a regular $V$ both types can occur in $U\cap D$, for instance at the two neighbours of a singleton, and the proof of Lemma~\ref{lem:key} above needs the longer count of Claims~\ref{cl:typeB}--\ref{cl:count}. For $2\le d\le 9$ every edge covered by Theorem~\ref{thm:long} is already critical by Theorems~\ref{thm:five}--\ref{thm:seven} and~\cite[Theorem~24]{ST20}, as such an edge has $k\ge d+1$. The same holds for Theorem~\ref{thm:runwalk} below. If $\{V,W\}$ is its only special edge, then any basic colouring for $VW$ shows that $VW$ is critical~\cite[Proposition~21(1)]{ST20}. Otherwise $t\ge d+2$ and there are at least two components, so $2k\ge d+3$, and for $2\le d\le9$ these edges are covered by the same results.

\subsection*{A long run after the long component}
The proof of Theorem~\ref{thm:long} looks at a run of $D$ only when it stands just before the first flipped component of a special edge. So the other runs may be long, and one long run next to $P_0$ can be handled by recolouring a chain of further special vertices.

\begin{theorem}\label{thm:runwalk}
Let $VW$ be an interlacing edge of $\SG(n,k)$, and let $P_0$ be a component of $C_n[V\cup W]$. Suppose that, after a rotation and possibly a reflection of $[n]$, $P_0=[1,t]$; let $R=[t+1,t+r]$ be the run of $D$ after $P_0$, and (if $C_n[V\cup W]$ is not connected) let $C_1$ be the component that starts at $t+r+1$. For a special edge $e\ne\{V,W\}$, let $Q_e$ be the flipped component with the smallest minimum, where the flipped components are those on which the end that agrees with $V$ on $P_0$ agrees with $W$. Suppose that $t\ge d+2$, and that for every special edge $e\ne\{V,W\}$ either $Q_e=C_1$ or the run of $D$ just before $Q_e$ has length one. If $Q_e=C_1$ for some $e$, suppose also that $t\ge 2r$. Then $VW$ is critical.
\end{theorem}

For $r=1$ this contains Theorem~\ref{thm:long}, and it allows long runs elsewhere, for example just before $P_0$. Without the chain below, that is, with $Y_e$ coloured $t+r$ as in Section~\ref{sec:colouring}, the colouring failed in every case with $Q_e=C_1$ and $r\ge2$ that we tested, for instance in all such cases with $t\ge d+2r$ and $n\le20$. The condition $t\ge2r$ cannot simply be dropped. In $\SG(23,7)$ let $V=\{1,3,5,7,9,11,20\}$ and $W=\{2,4,6,8,10,18,22\}$, so that $P_0=[1,11]$, $R=[12,17]$, $C_1=\{18\}$, the other runs of $D$ have length one, and $t=11=d+2=2r-1$. The construction in the proof below is still defined. Let $e$ and $e'$ be the special edges obtained by flipping the components $\{18\},\{20\}$ and $\{20\},\{22\}$, respectively. Then the vertex $U=\{2,4,6,8,10,17,19\}$ is stuck: $17$ is blocked by $S_5^e=\{3,5,7,9,11,20,22\}$ and $19$ by $Z_{e'}=\{1,3,5,7,9,11,22\}$. But $U$ is disjoint from $X_e=\{1,3,5,7,9,11,18\}$, which also has colour $s$. (The edge $VW$ is critical by Theorem~\ref{thm:seven}(iii).)

\begin{proof}
If $C_n[V\cup W]$ is connected, then $\{V,W\}$ is the only special edge and $VW$ is critical by~\cite[Proposition~21]{ST20}; so assume that $C_1$ exists, and hence $d\ge2$. Name $V$ and $W$ so that $t\in V$. Then $V\cap P_0$ and $W\cap P_0$ consist of the elements of $[1,t]$ with the parity of $t$ and of $t+1$, respectively; in particular, for $x\in[0,t]$ with $x\equiv t\pmod 2$, the set $W\cap[1,x]$ has $\lfloor x/2\rfloor$ elements. As $VW$ is interlacing, $\min(C_1)\in W$. For a special edge $e\ne\{V,W\}$ let $X_e$ be the end that agrees with $V$ on $P_0$ and $Y_e$ the other end; every component that meets $[1,\min(Q_e))$ is not flipped.

We say that $e$ has \emph{kind~1} if the run just before $Q_e$ has length one, and \emph{kind~2} if $Q_e=C_1$ and $r\ge2$; by assumption every special edge $e\ne\{V,W\}$ has one of the two kinds. For $e$ of kind~1 let $c_e=\min(Q_e)-1$; it has type~A if $\min(Q_e)\in V$ and type~B if $\min(Q_e)\in W$. Let $Z_e$ be the end of $e$ that does not contain $\min(Q_e)$, so $Z_e=X_e$ for type~A and $Z_e=Y_e$ for type~B (this is the vertex $Z_e$ of Section~\ref{sec:structure} once the names of $V$ and $W$ are chosen so that $1\in V$). For $e$ of kind~2 we have $t\in X_e$, and $\min(C_1)\in X_e$ as $C_1$ is flipped. For $e$ of kind~2 and $0\le j\le r-1$ put
\[
S_j^e=(Y_e\setminus P_0)\cup\bigl(W\cap[1,t-2j]\bigr)\cup\bigl(V\cap[t-2j+1,t]\bigr),
\]
so $S_0^e=Y_e$, and for $j\ge1$ the set $S_j^e$ arises from $Y_e$ by exchanging $t-1,t-3,\dots,t-2j+1$ for $t,t-2,\dots,t-2j+2$. As $t-2j\ge t-2r+2\ge2$, all these elements lie in $P_0$. The set $S_j^e$ is a special vertex: it has $k$ elements, and it is independent, since for $j\ge1$ within $P_0$ the largest element of its $W$-part is $t-2j-1$ and the smallest element of its $V$-part is $t-2j+2$, and $t+1,n\in D$. Its complement $T_j^e=(V\cup W)\setminus S_j^e$ equals $(X_e\setminus P_0)\cup(V\cap[1,t-2j])\cup(W\cap[t-2j+1,t])$; for $j\ge1$ it contains the adjacent elements $t-2j$ and $t-2j+1$, so $S_j^e$ is not an end of a special edge.

Define $f$ as follows: $f(Z_e)=c_e$ for every $e$ of kind~1; $f(S_j^e)=t+1+j$ for every $e$ of kind~2 and $0\le j\le r-1$; $f(U)=s$ for every other special vertex $U$; and if $U\cap D\ne\emptyset$, then $f(U)$ is an element of $U\cap D$ that is not blocked for $U$, where $c$ is blocked for $U$ if some special vertex $Z$ with $f(Z)=c$ is disjoint from $U$; if every element of $U\cap D$ is blocked, then $f(U)=s$ and we call $U$ \emph{stuck}. No special vertex receives two colours: an end of a special edge determines the edge, $Z_e$ and $Y_{e'}$ are ends of edges of different kinds, and for $j\ge1$ the vertex $S_j^e$ is not an end and determines $j=|S_j^e\cap V\cap P_0|$ and $Y_e=(S_j^e\setminus P_0)\cup(W\cap P_0)$. If $r\ge2$, then every colour $c_e$ is at least $t+r+2$, so it exceeds the \emph{chain colours} $t+1,\dots,t+r$: indeed $c_e\notin R$ as $R$ has length at least two, and $c_e-1\in V\cup W$.

As in the proof of Theorem~\ref{thm:main}, two disjoint special vertices form a special edge $e$, and if $e\ne\{V,W\}$, exactly one of them has a colour in $D$; vertices of colour $c\in D$ that meet $D$ contain $c$; and a special vertex of colour $c$ meets every vertex of colour $c$ that meets $D$. Hence $f$ is a proper colouring of $\SG(n,k)-VW$ with $d+1$ colours once we know: (a) every special vertex disjoint from a stuck vertex has a colour in $D$, and (b) any two stuck vertices meet. These follow from the next lemma.

\begin{lemma}\label{lem:stuck}
If $U$ is stuck, then $r\ge2$ and, for some $e$ of kind~2, one of the following holds:
\begin{enumerate}
\item[(i)] $U\cap D=\{t+1\}$ and $U\setminus D=X_e\setminus\{t\}$;
\item[(ii)] $U\cap D=\{t+1+j\}$ with $1\le j\le r-2$, and $U\setminus D=T_j^e\setminus\{u\}$ with $u\in\{t-2j,t-2j+1\}$;
\item[(iii)] $U\cap D=\{t+1+j,t+3+j\}$ with $0\le j\le r-4$, and $U\setminus D=T_j^e\cap T_{j+2}^e$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each $c\in U\cap D$ fix a special vertex $Z(c)$ of colour $c$ disjoint from $U$. If $c$ is a colour $c_e$ of type A, then $Z(c)\supseteq V\cap P_0$; if it has type B, then $Z(c)\supseteq W\cap P_0$; and if $c=t+1+j$ is a chain colour, then $Z(c)=S_j^{e}$ for some $e$ of kind~2. As in the proof of Theorem~\ref{thm:long}, $U$ meets $P_0$ because $t\ge d+2$, so $U\cap D$ cannot contain colours of both types. If $U\setminus D$ lies in a $k$-subset $Z'$ of $V\cup W$, then $|U\cap D|=|Z'\setminus U|$. In Cases A and B below we find an injective map from $U\cap D$ into $Z'\setminus U$ that misses an element of $Z'\setminus U$, a contradiction.

\emph{Case A: some colour in $U\cap D$ has type A.} Then $c_1=\max(U\cap D)$ is not a chain colour, so it has type A; let $Z(c_1)=X_e$ with $c_e=c_1$, so $U\setminus D\subseteq Y_e$ and $Y_e\cap[1,c_1)=W\cap[1,c_1)$. Map each colour $c\in U\cap D$ of type A to $c-1\in W\cap[1,c_1)$, which lies in $Y_e\setminus U$; if $r\ge2$, then $c-1>t$. Let $t+1+j_1<\dots<t+1+j_m$ be the chain colours in $U$. As $U$ is independent, $j_{i+1}\ge j_i+2$, so $j_1\le r+1-2m$. As $Z(t+1+j_1)=S_{j_1}^{e'}$ for some $e'$, the set $U$ misses $W\cap[1,t-2j_1]$, which lies in $Y_e$ and has $\lfloor(t-2j_1)/2\rfloor\ge 2m-1\ge m$ elements, because $t-2j_1\ge t-2r-2+4m\ge 4m-2$. Map the chain colours injectively into this set. All images are distinct, as the chain colours are mapped into $[1,t]$, and they miss $c_1+1=\min(Q_e)$, which lies in $V$, hence in $Y_e$ as $Q_e$ is flipped, and not in $U$.

\emph{Case B: some colour in $U\cap D$ has type B.} Then $c_1=\max(U\cap D)$ has type B; let $Z(c_1)=Y_e$ with $c_e=c_1$, so $U\setminus D\subseteq X_e$ and $X_e\cap[1,c_1)=V\cap[1,c_1)$. Map each colour $c$ of type B to $c-1\in V\cap[1,c_1)$, which lies in $X_e\setminus U$; if $r\ge2$, then $c-1>t$. Let $j^*$ be the largest $j$ with $t+1+j\in U$, if any. As $Z(t+1+j^*)=S_{j^*}^{e'}$, the set $U$ misses $V\cap[t-2j^*+1,t]$. Map $t+1$ to $t$, which is not in $U$, and $t+1+j$ with $1\le j\le j^*$ to $t-2j+2\in V\cap[t-2j^*+1,t]$. These images lie in $V\cap P_0\subseteq X_e$, and they are distinct from each other, since $t+1$ and $t+2$ are not both in $U$, and from the images of the colours of type B, which exceed $t$. Again $c_1+1=\min(Q_e)\in W\cap Q_e\subseteq X_e$ is missed.

Consequently $U\cap D$ consists of chain colours; in particular some special edge has kind~2, and $r\ge2$.

\emph{Case C: $U\cap D=\{t+1+j_1,\dots,t+1+j_m\}$ consists of chain colours,} with $j_1<\dots<j_m$ and $j_{i+1}\ge j_i+2$; let $Z(t+1+j_i)=S_{j_i}^{e_i}$. Then $U\setminus D$ lies in the intersection of the sets $T_{j_i}^{e_i}$. On $P_0$ this intersection is $(V\cap[1,t-2j_m])\cup(W\cap[t-2j_1+1,t])$, with $|V\cap P_0|-j_m+j_1$ elements, and outside $P_0$ it lies in $X_{e_1}\setminus P_0$, with $k-|V\cap P_0|$ elements. So $k-m=|U\setminus D|\le k-(j_m-j_1)\le k-2(m-1)$, and $m\le2$.

Let $m=1$, $j=j_1$ and $e=e_1$. If $j=r-1$, then $t+r\in U$ is adjacent to $\min(C_1)\in T_j^e$, and $U$ misses one of the adjacent elements $t-2j,t-2j+1$ of $T_j^e$, so $|U\setminus D|\le k-2$, which is impossible. If $j=0$, then $U$ misses $t\in X_e=T_0^e$, which is adjacent to $t+1$, so $U\setminus D=X_e\setminus\{t\}$; this is (i). If $1\le j\le r-2$, then $U$ misses one element $u$ of the adjacent pair $t-2j,t-2j+1$, so $U\setminus D=T_j^e\setminus\{u\}$; this is (ii).

Let $m=2$. Then $j_2=j_1+2$ and all inequalities above are equalities; in particular $X_{e_1}\setminus P_0=X_{e_2}\setminus P_0$, so $e_1=e_2=e$ and $U\setminus D=T_{j_1}^e\cap T_{j_1+2}^e$. If $j_1+2=r-1$, then $t+r\in U$ is adjacent to $\min(C_1)$, which lies in this intersection, a contradiction. So $j_1\le r-4$, and we have (iii).
\end{proof}

Now (a). A special vertex is disjoint from $U$ if and only if it lies in $(V\cup W)\setminus U$. In case (i) this set is $Y_e\cup\{t\}$; its independent $k$-subsets are $Y_e=S_0^e$ and $Y_e\cup\{t\}\setminus\{t-1\}=S_1^e$. In case (ii) it is $S_j^e\cup\{u\}$, and $u$ has exactly one neighbour in $S_j^e$: for $u=t-2j+1$ it is $t-2j+2$, which gives $S_{j-1}^e$, and for $u=t-2j$ it is $t-2j-1$, which gives $S_{j+1}^e$. In case (iii) it is $S_j^e\cup\{t-2j-2,t-2j\}$, with $k+2$ elements; it contains the four consecutive elements $a=t-2j-3,\dots,a+3=t-2j$, but not $a-1$ or $a+4$. An independent $k$-subset omits exactly two elements, both from this $4$-path, and keeps $\{a,a+2\}$, $\{a+1,a+3\}$ or $\{a,a+3\}$; this gives $S_j^e$, $S_{j+2}^e$ and $S_{j+1}^e$. All these vertices have chain colours. For (b), every stuck vertex contains $V\cap[1,t-2r+2]$, which contains $t-2r+2\ge2$; so any two stuck vertices meet.
\end{proof}

\section{Five-chromatic Schrijver graphs}\label{sec:five}

In this section $VW$ is any edge of $\SG(n,k)$, $n=2k+d$, and $D=[n]\setminus(V\cup W)$; no end needs to be regular. Special vertices and special edges are defined as in Section~\ref{sec:structure}; the definition does not use regularity. Since $V$ and $W$ contain no two consecutive elements, the elements of each component $P$ of $C_n[V\cup W]$ alternate between $V$ and $W$, and we put $\sigma(P)=|W\cap P|-|V\cap P|\in\{-1,0,1\}$ as in (S3). If $\{X,Y\}$ is a special edge, then $X\cap P$ and $Y\cap P$ are disjoint, cover $P$ and contain no two consecutive elements, so they alternate along $P$, and $X\cap P$ is $V\cap P$ or $W\cap P$. Conversely, let $F$ be a set of components with $\sum_{P\in F}\sigma(P)=0$, and let $X$ consist of the elements of $W$ in the components in $F$ and the elements of $V$ in the other components. Then $|X|=|V|+\sum_{P\in F}\sigma(P)=k$. Two elements of $V\cup W$ that are consecutive on $C_n$ lie in the same component, one in $V$ and the other in $W$, so exactly one of them is in $X$. Hence $X$ and $(V\cup W)\setminus X$ form a special edge; we say that it is \emph{obtained by flipping} the components in $F$, and call the components in $F$ \emph{flipped} (without the normalization of Section~\ref{sec:structure}). Every special edge arises in this way (the condition on $F$ holds because $|X|=k$), the empty set gives $\{V,W\}$, and $F$ and its complement give the same edge. An element of a flipped component lies in $X$ if and only if it lies in $W$, and an element of any other component lies in $X$ if and only if it lies in $V$.

\begin{lemma}\label{lem:one}
Suppose that $\{X,Y\}$ is the only special edge other than $\{V,W\}$, and that some $c\in D$ has $c-1\in Y$ and $c+1\in Y$. Then $VW$ is critical.
\end{lemma}

\begin{proof}
We use the elements of $D$ and one more colour $s$ as colours. Let $f(X)=c$, and let $f(U)=s$ for every other special vertex $U$. If $U\cap D\ne\emptyset$, let $f(U)$ be an element of $U\cap D$, chosen different from $c$ if $U\cap X=\emptyset$. This is possible: if $U\cap X=\emptyset$ and $U\cap D=\{c\}$, then $U\setminus\{c\}\subseteq Y$, and $U$ avoids $c-1$ and $c+1$ because it contains $c$; so the $k-1$ elements of $U\setminus\{c\}$ lie in $Y\setminus\{c-1,c+1\}$, which has only $k-2$ elements. The colour class of $s$ consists of special vertices other than $X$. Two disjoint special vertices form a special edge, and $X$ has colour $c$, so $VW$ is the only edge inside this class. The class of $c$ consists of $X$ and of vertices that contain $c$ and meet $X$. Every other class consists of vertices that contain a common element. So $f$ is a proper $(d+1)$-colouring of $\SG(n,k)-VW$, and $VW$ is critical.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Let $n=2k+3$, so $|D|=3$. By~\cite[Theorem~20]{ST20} no non-interlacing edge is critical, so let $VW$ be interlacing. A \emph{run} of $D$ is a maximal set of cyclically consecutive elements of $D$, and $C_n[V\cup W]$ has as many components as $D$ has runs. The elements of $V\cup W$ alternate between $V$ and $W$ in their cyclic order, so for every run of $D$, the element of $V\cup W$ just before the run and the one just after it lie one in $V$ and one in $W$. They also lie in different components when $D$ has at least two runs. Therefore, if $\{c\}$ is a run of $D$ and the special edge $\{X,Y\}$ is obtained by flipping a set of components that contains exactly one of the components of $c-1$ and $c+1$, then $c-1$ and $c+1$ both lie in $X$ or both lie in $Y$.

If $D$ is a single run, then $C_n[V\cup W]$ is connected, and $VW$ is critical by~\cite[Proposition~21]{ST20}.

Suppose that $D$ has two runs, a run $\{c\}$ and a run of two elements. Then $C_n[V\cup W]$ has two components $P_1$ and $P_2$, with $|P_1|+|P_2|=2k$. If both have odd size, $VW$ is critical by~\cite[Proposition~21]{ST20}. Otherwise both have even size, so $\sigma(P_1)=\sigma(P_2)=0$, and the only special edge $\{X,Y\}$ other than $\{V,W\}$ is obtained by flipping $P_1$ (or, equivalently, $P_2$). One of $c-1$ and $c+1$ lies in $P_1$ and the other in $P_2$, so both lie in the same end of $\{X,Y\}$, and $VW$ is critical by Lemma~\ref{lem:one}.

Finally, suppose that $D$ has three runs, each of one element. If $V$ or $W$ is regular, then $VW$ is critical by Theorem~\ref{thm:main}, so assume that neither is. As $V$ is not regular, some three consecutive elements avoid $V$, so some gap of $V$ (a maximal set of consecutive elements outside $V$) has at least three elements. Since $VW$ is interlacing, every gap of $V$ contains exactly one element of $W$. As no two elements of $D$ are consecutive, this gap is $\{c,w,c'\}$ with $w\in W$ and $c,c'\in D$, and $\{w\}$ is a component of $C_n[V\cup W]$ with $\sigma(\{w\})=1$. In the same way, since $W$ is not regular, $\{v\}$ is a component with $\sigma(\{v\})=-1$ for some $v\in V$. The third component $P$ has $\sigma(P)=0$, because the values of $\sigma$ on all components add up to $|W|-|V|=0$. The sets of components with $\sigma$-sum $0$ are $\emptyset$, $\{P\}$, $\{\{v\},\{w\}\}$ and the set of all three components, so the only special edge $\{X,Y\}$ other than $\{V,W\}$ is obtained by flipping $P$. Let $c$ be one of the two elements of $D$ next to $P$. Then one of $c-1$ and $c+1$ lies in $P$ and the other one is $v$ or $w$, so both lie in the same end of $\{X,Y\}$, and $VW$ is critical by Lemma~\ref{lem:one}.
\end{proof}

\section{Six-chromatic Schrijver graphs}\label{sec:six}

We keep the notation of Section~\ref{sec:five}: $VW$ is an edge of $\SG(n,k)$ with $n=2k+d$, and special edges are obtained by flipping sets of components of $C_n[V\cup W]$ whose values of $\sigma$ add up to $0$. For a set $F$ of components with $\sum_{P\in F}\sigma(P)=0$ let $X_F$ be the special vertex that contains the elements of $W$ in the components in $F$ and the elements of $V$ in the other components, so that flipping $F$ gives the special edge $\{X_F,X_{\bar F}\}$, where $\bar F$ is the set of the other components. Two special vertices $X_F$ and $X_G$ \emph{agree} on a component $P$ if $X_F\cap P=X_G\cap P$, that is, if $P$ lies in both or in neither of $F$ and $G$. On any other component one of them meets $P$ in $V\cap P$ and the other in $W\cap P$, so $X_F\cap X_G$ is the union of the sets $X_F\cap P$ over the components $P$ on which they agree. If $VW$ is interlacing, then, as observed in the proof of Theorem~\ref{thm:five}, for every run $\{c\}$ of $D$ and every special edge obtained by flipping a set that contains exactly one of the components of $c-1$ and $c+1$, the elements $c-1$ and $c+1$ lie in the same end of that special edge (the \emph{separator fact}).

\begin{lemma}\label{lem:several}
Let $e_1,\dots,e_m$ be the special edges other than $\{V,W\}$. For each $i$ let $Z_i$ be an end of $e_i$, let $Y_i$ be the other end, and let $c_i\in D$ with $c_i-1,c_i+1\in Y_i$. Suppose that for every set $T$ of at least two distinct elements of $\{c_1,\dots,c_m\}$, and every choice of indices $i(c)$ with $c_{i(c)}=c$ for $c\in T$, the set $\bigl(\bigcap_{c\in T}Y_{i(c)}\bigr)\setminus N(T)$ has fewer than $k-|T|$ elements, where $N(T)=\{c-1,c+1:c\in T\}$. Then $VW$ is critical.
\end{lemma}

\begin{proof}
Colour $Z_i$ with $c_i$ for each $i$, which is consistent as a special vertex lies in at most one special edge, and colour every other special vertex with $s$. Every vertex $U$ that meets $D$ receives an element of $U\cap D$ that is not in $B(U)=\{c_i:U\cap Z_i=\emptyset\}$. Such an element exists. Otherwise $T=U\cap D\subseteq B(U)$, so for each $c\in T$ there is an index $i(c)$ with $c_{i(c)}=c$ and $U\cap Z_{i(c)}=\emptyset$; then $U\cap(V\cup W)\subseteq Y_{i(c)}$, and as $U$ contains $T$ it avoids $N(T)$. Hence $U\setminus T\subseteq\bigl(\bigcap_{c\in T}Y_{i(c)}\bigr)\setminus N(T)$. If $|T|=1$ this set lies in $Y_{i(c)}\setminus\{c-1,c+1\}$, which has $k-2$ elements, and if $|T|\ge2$ it has fewer than $k-|T|$ elements by assumption; both contradict $|U\setminus T|=k-|T|$. The class of $s$ consists of special vertices other than the $Z_i$; two disjoint special vertices form a special edge, and every special edge other than $\{V,W\}$ has an end $Z_i$ outside this class, so $VW$ is the only edge inside it. If $i\ne j$ and $Z_i\cap Z_j=\emptyset$, then $\{Z_i,Z_j\}$ is a special edge, which must be both $e_i$ and $e_j$, which is impossible; so the vertices $Z_i$ with $c_i=c$ pairwise intersect, and every other vertex of colour $c$ contains $c$ and meets each of them. So we have a proper $(d+1)$-colouring of $\SG(n,k)-VW$, and $VW$ is critical.
\end{proof}

For $m=1$ this is Lemma~\ref{lem:one}. The next lemma uses a colouring that is not basic: a vertex that meets $D$ receives the special colour.

\begin{lemma}\label{lem:twotwo}
Suppose that $VW$ is interlacing, that $D$ consists of two runs $\{a,a+1\}$ and $\{b,b+1\}$, that both components of $C_n[V\cup W]$ have even size, and that the component $P$ ending at $a-1$ has at least four elements. Then $VW$ is critical.
\end{lemma}

\begin{proof}
Exchanging $V$ and $W$ if necessary, we may assume $a-1\in W$; then $a-2\in V$ and $a-3\in W$ lie in $P$, and, as $VW$ is interlacing, the first element $a+2$ of the other component $Q$ lies in $V$. Both components have $\sigma=0$, so the only special edge $\{X,Y\}$ other than $\{V,W\}$ is obtained by flipping $Q$; let $Y=(W\cap P)\cup(V\cap Q)$ be its end containing $a-1$ and $a+2$. Put
\[
S^*=(X\setminus\{a-2\})\cup\{a-1\},\qquad U_a=(Y\setminus\{a-1\})\cup\{a\}.
\]
These are vertices: they have $k$ elements, as $a-2\in V\cap P\subseteq X$ and $a-1\in W\cap P\subseteq Y$; the neighbours of $a-1$ are $a-2\notin S^*$ and $a\in D$, and those of $a$ are $a-1\notin U_a$ and $a+1\in D$. Moreover $S^*$ is a special vertex different from $V$ and $W$, as $a-1\in S^*\setminus V$ and $S^*=W$ would force $V\cap P=\{a-2\}$. Colour $X$ with $a$, $S^*$ with $a+1$, $U_a$ and all other special vertices with $s$, and every other vertex $U$ with the largest element of $U\cap D$ that is not blocked for $U$, where $a$ is blocked if $U\cap X=\emptyset$ and $a+1$ is blocked if $U\cap S^*=\emptyset$.

Every such $U$ receives a colour. This is clear if $U$ contains $b$ or $b+1$. Otherwise $U\cap D$ is $\{a\}$ or $\{a+1\}$. If $U\cap D=\{a\}$ and $U\cap X=\emptyset$, then $U\setminus\{a\}\subseteq Y\setminus\{a-1\}$, a set of $k-1$ elements, so $U=U_a$. If $U\cap D=\{a+1\}$ and $U\cap S^*=\emptyset$, then $U\setminus\{a+1\}$ lies in $\bigl((V\cup W)\setminus S^*\bigr)\setminus\{a+2\}=(Y\setminus\{a-1,a+2\})\cup\{a-2\}$, which has $k-1$ elements; so $U$ would contain the adjacent elements $a-2$ and $a-3\in W\cap P\subseteq Y$, which is impossible.

The class of $s$ consists of $U_a$ and the special vertices other than $X$ and $S^*$. Two disjoint special vertices form $\{V,W\}$ or $\{X,Y\}$. A special vertex disjoint from $U_a$ is a $k$-subset of $X\cup\{a-1\}$, hence $X$ or $(X\setminus\{x\})\cup\{a-1\}$ for some $x$, and then $x=a-2$ because $a-2$ and $a-1$ are adjacent; so it is $X$ or $S^*$. Thus $VW$ is the only edge inside the class of $s$. The other vertices of colour $a$ contain $a$ and meet $X$, those of colour $a+1$ contain $a+1$ and meet $S^*$, and the vertices of colour $b$ or $b+1$ contain $b$ or $b+1$, respectively. So the colouring is a proper $5$-colouring of $\SG(n,k)-VW$, and $VW$ is critical.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
Let $n=2k+4$ and $k\ge3$. By~\cite[Theorem~20]{ST20} and Theorem~\ref{thm:main} we may assume that $VW$ is interlacing and that both ends are non-regular. The runs of $D$ have lengths $(4)$, $(3,1)$, $(2,2)$, $(2,1,1)$ or $(1,1,1,1)$, and the two elements of $V\cup W$ next to a run lie one in $V$ and one in $W$.

\emph{Runs $(4)$.} Then $C_n[V\cup W]$ is connected and~\cite[Proposition~21]{ST20} applies.

\emph{Runs $(3,1)$.} If the two components have odd size,~\cite[Proposition~21]{ST20} applies. Otherwise both have $\sigma=0$, the only special edge other than $\{V,W\}$ is obtained by flipping one of them, and the run of length one separates them, so Lemma~\ref{lem:one} applies.

\emph{Runs $(2,2)$.} If the two components have odd size,~\cite[Proposition~21]{ST20} applies. Otherwise their sizes are even and add up to $2k\ge6$, so one of them has at least four elements. Choosing the run that follows this component as $\{a,a+1\}$, Lemma~\ref{lem:twotwo} applies.

\emph{Runs $(2,1,1)$.} There are three components, with values of $\sigma$ equal to $1,-1,0$ in some order or to $0,0,0$. In the first case the only special edge other than $\{V,W\}$ is obtained by flipping the component $R$ with $\sigma(R)=0$. At most one of the two runs next to $R$ has length two, so a run $\{c\}$ of length one separates $R$ from another component, and Lemma~\ref{lem:one} applies by the separator fact. In the second case let $P_1$ be the component between the two runs of length one, and label these runs $\{c\},\{c'\}$ and the other components $P_0,P_2$ so that $c-1\in P_0$, $c+1,c'-1\in P_1$ and $c'+1\in P_2$. The special edges other than $\{V,W\}$ are $e_j$, obtained by flipping $P_j$, for $j=0,1,2$. By the separator fact, $c$ has both neighbours in one end of $e_0$ and of $e_1$, and $c'$ in one end of $e_2$. Assign $c$ to $e_0$ and $e_1$ and $c'$ to $e_2$, with $Y_j$ the end of $e_j$ that contains the two neighbours of its colour. In Lemma~\ref{lem:several} only $T=\{c,c'\}$ occurs. The ends $Y_0$ and $Y_2$ agree either exactly on $P_1$ or exactly on $P_0$ and $P_2$. In the first case $c+1\in Y_0$ and $c'-1\in Y_2$ would both lie in the common part of $P_1$, but they are the two end elements of a path of even size and lie in different parts. So $Y_0\cap Y_2$ consists of parts of $P_0$ and $P_2$; it has $k-|P_1|/2$ elements and contains $c-1$ and $c'+1$, so at most $k-|P_1|/2-2<k-2$ elements of it lie outside $N(T)$. Similarly $Y_1$ and $Y_2$ agree exactly on $P_0$ or exactly on $P_1$ and $P_2$; the second case is excluded in the same way, and in the first $Y_1\cap Y_2$ lies in $P_0$ and contains $c-1$, so at most $|P_0|/2-1\le k-3$ of its elements lie outside $N(T)$. Lemma~\ref{lem:several} applies.

\emph{Runs $(1,1,1,1)$.} Since $VW$ is interlacing, every gap of $V$ (a maximal set of consecutive elements outside $V$) contains exactly one element of $W$, and no two elements of $D$ are consecutive. As $V$ is not regular, some gap of $V$ has at least three elements, so it is $\{c,w,c'\}$ with $c,c'\in D$ and $w\in W$, and $\{w\}$ is a component with $\sigma=1$. Similarly, as $W$ is not regular, some $\{v\}$ with $v\in V$ is a component with $\sigma=-1$. The other two components have values of $\sigma$ adding up to $0$.

Suppose first that these values are $1$ and $-1$. A component with $\sigma=-1$ begins and ends with an element of $V$, so the next component begins with an element of $W$ and, as no component has $\sigma=0$, has $\sigma=1$; so the values of $\sigma$ alternate along the cycle. Label the components $P_1,\dots,P_4$ in increasing order with $\sigma(P_1)=\sigma(P_3)=-1$, write $L_i=|P_i|$, and let $c_i$ be the element of $D$ with $c_i-1\in P_i$ and $c_i+1\in P_{i+1}$ (indices modulo $4$). The special edges other than $\{V,W\}$ are $g$, obtained by flipping $P_1$ and $P_2$, and $g'$, obtained by flipping $P_2$ and $P_3$; by the separator fact, $c_2$ and $c_4$ have both neighbours in one end of $g$, and $c_1$ and $c_3$ in one end of $g'$. For the choice $c_2$ for $g$ and $c_1$ for $g'$, the ends containing the neighbours are $Y=(W\cap P_1)\cup(W\cap P_2)\cup(V\cap P_3)\cup(V\cap P_4)$ and $Y'=(V\cap P_1)\cup(W\cap P_2)\cup(W\cap P_3)\cup(V\cap P_4)$, so $Y\cap Y'=(W\cap P_2)\cup(V\cap P_4)$ has $(L_2+L_4)/2$ elements and contains $c_1+1$ and $c_2-1$, which coincide only if $L_2=1$. Hence, as $L_2+L_4<2k$, fewer than $k-2$ elements of $Y\cap Y'$ lie outside $N(\{c_1,c_2\})$, unless $L_2=1$ and $(1+L_4)/2-1\ge k-2$, that is, $L_1=L_2=L_3=1$. In the same way the choice $c_4$ for $g$ and $c_3$ for $g'$ satisfies the hypothesis of Lemma~\ref{lem:several} unless $L_1=L_3=L_4=1$. As $L_1+L_2+L_3+L_4=2k\ge6$, one of the two choices works.

Suppose finally that the two values are $0$, and let $Q,Q'$ be the components with $\sigma=0$. The special edges other than $\{V,W\}$ are obtained by flipping $\{Q\}$, $\{Q'\}$ and $\{Q,Q'\}$. Each of $Q$ and $Q'$ is next to two other components, at most one of which has $\sigma=0$, so it is next to $\{v\}$ or $\{w\}$; let $t\in D$ separate $Q$ from $\{v\}$ or $\{w\}$, and $t'\in D$ separate $Q'$ from $\{v\}$ or $\{w\}$. By the separator fact, $t$ has both neighbours in one end of each of the special edges obtained by flipping $\{Q\}$ and $\{Q,Q'\}$, and $t'$ in one end of the one obtained by flipping $\{Q'\}$; we assign them in this way and write $Y_Q$, $Y_{QQ'}$, $Y_{Q'}$ for the ends that contain both neighbours of the assigned element. Note that $t\ne t'$, so in Lemma~\ref{lem:several} only $T=\{t,t'\}$ occurs. For $F\in\{\{Q\},\{Q'\},\{Q,Q'\}\}$ the vertex $X_F$ contains $v$ but not $w$, and $X_{\bar F}$ contains $w$ but not $v$. The ends $Y_Q$ and $Y_{Q'}$ agree either exactly on $\{v\}$ and $\{w\}$, when both contain the same one of $v,w$, or exactly on $Q$ and $Q'$. In the first case $Y_Q\cap Y_{Q'}$ is that one element, which is a neighbour of $t$; in the second it consists of parts of $Q$ and $Q'$, has $k-1$ elements and contains the neighbours of $t$ in $Q$ and of $t'$ in $Q'$. The ends $Y_{QQ'}$ and $Y_{Q'}$ agree either exactly on $Q$ or exactly on $\{v\}$, $\{w\}$ and $Q'$. In the first case the intersection lies in $Q$ and contains the neighbour of $t$ in $Q$; in the second its part outside $Q'$ is the neighbour of $t$ outside $Q$, and its part in $Q'$ contains the neighbour of $t'$ in $Q'$. In all cases at most $k-3$ elements lie outside $N(\{t,t'\})$, as $|Q|,|Q'|\ge2$, and Lemma~\ref{lem:several} applies.
\end{proof}

For $k=2$ the proof breaks down exactly at the edges for which the conclusion of Theorem~\ref{thm:six} fails. Up to rotation and reflection these are the edges of $\SG(8,2)$ joining $\{1,5\}$ and $\{2,6\}$, with runs $(2,2)$ and two components of size two, and joining $\{1,5\}$ and $\{3,7\}$, with four components of size one; by~\cite[Theorem~26]{ST20} neither is critical.

\section{A contraction lemma}\label{sec:contract}

In this section $n=2k+d$ with $k\ge2$ and $d\ge1$, elements of $[n]$ are taken modulo $n$, and $VW$ is an edge of $\SG(n,k)$. We write $\SG(n-2,k-1)$ also for the Schrijver graph of any cycle with $n-2$ elements.

\begin{lemma}\label{lem:contract}
Suppose that $x,x+2\in V$ and $x+1\in W$. Let $C_{n-2}$ be the cycle on $[n]\setminus\{x,x+1\}$ in the induced cyclic order, so that $x-1$ and $x+2$ are consecutive in it, and let $\SG(n-2,k-1)$ be formed with respect to $C_{n-2}$. Put $V'=V\setminus\{x\}$ and $W'=W\setminus\{x+1\}$. Then $V'W'$ is an edge of $\SG(n-2,k-1)$, and there is a homomorphism $\varphi\colon\SG(n,k)\to\SG(n-2,k-1)$ such that $\varphi(A)\subseteq A$ for every vertex $A$ and $VW$ is the only edge that $\varphi$ maps onto $V'W'$. In particular, if $V'W'$ is critical in $\SG(n-2,k-1)$, then $VW$ is critical in $\SG(n,k)$.
\end{lemma}

\begin{proof}
The sets $V'$ and $W'$ are disjoint, have $k-1$ elements and avoid $x$ and $x+1$. The only pair of consecutive elements of $C_{n-2}$ that is not consecutive in $C_n$ is $\{x-1,x+2\}$. Since $x-1\notin V$ (it is next to $x\in V$) and $x+2\notin W$ (it is next to $x+1\in W$), neither $V'$ nor $W'$ contains this pair, so $V'W'$ is an edge of $\SG(n-2,k-1)$.

For a vertex $A$ of $\SG(n,k)$ let $\varphi(A)=A\setminus\{a\}$, where the element $a\in A$ is chosen as follows (note that $A$ contains at most one of $x$ and $x+1$):
\begin{itemize}
\item[(i)] $a=x$ if $x\in A$;
\item[(ii)] $a=x+1$ if $x+1\in A$;
\item[(iii)] $a=x+2$ if $x,x+1\notin A$ and $x+2\in A$;
\item[(iv)] otherwise $a$ is the first element of $A\cap W'$ after $x+2$ in the cyclic order if $A\cap W'\ne\emptyset$, and a fixed but arbitrary element of $A$ if $A\cap W'=\emptyset$.
\end{itemize}
In each case $\varphi(A)$ has $k-1$ elements and avoids $x$ and $x+1$. It does not contain both $x-1$ and $x+2$: in case (i) $A$ avoids $x-1$, in case (ii) $A$ avoids $x+2$, and in cases (iii) and (iv) $\varphi(A)$ avoids $x+2$. So $\varphi(A)$ is a vertex of $\SG(n-2,k-1)$. If $A$ and $B$ are disjoint, then so are $\varphi(A)\subseteq A$ and $\varphi(B)\subseteq B$, which are nonempty as $k\ge2$; so $\varphi$ is a homomorphism.

Rules (i) and (ii) give $\varphi(V)=V'$ and $\varphi(W)=W'$. Conversely, let $AB$ be an edge of $\SG(n,k)$ with $\{\varphi(A),\varphi(B)\}=\{V',W'\}$, named so that $\varphi(A)=V'$ and $\varphi(B)=W'$. Then $A=V'\cup\{a\}$ with $a$ the deleted element. If $x+1\in A$, then $A$ contains both $x+1$ and $x+2\in V'$, which is impossible. If $x,x+1\notin A$, then $x+2\in V'\subseteq A$, so rule (iii) deletes $x+2$, contradicting $x+2\in\varphi(A)$. Hence $x\in A$, and $A=V'\cup\{x\}=V$. Now $B$ is disjoint from $V$, so $x,x+2\notin B$. If $x+1\in B$, then $B=W'\cup\{x+1\}=W$. Otherwise rule (iv) applies to $B$, and as $B\supseteq W'\ne\emptyset$ it deletes an element of $W'$, contradicting $\varphi(B)=W'$. Hence $\{A,B\}=\{V,W\}$.

Finally, $n-2=2(k-1)+d$, so $\chi(\SG(n-2,k-1))=d+2$. If $V'W'$ is critical, let $c$ be a proper colouring of $\SG(n-2,k-1)-V'W'$ with $d+1$ colours. For every edge $AB\ne VW$ of $\SG(n,k)$, the pair $\varphi(A)\varphi(B)$ is an edge of $\SG(n-2,k-1)$ other than $V'W'$, so $c\circ\varphi$ is a proper colouring of $\SG(n,k)-VW$ with $d+1$ colours, and $VW$ is critical.
\end{proof}

Rules (i) and (ii) are forced, and the deletion maps of~\cite{KS17} and~\cite{AS25} satisfy them after a rotation. Rules (iii) and (iv) make the preimage of $V'W'$ unique. With largest-element deletion this fails already in $\SG(8,2)$: for $V=\{1,7\}$, $W=\{4,8\}$ and $x=7$, both $VW$ and $\{1,6\}\{4,8\}$ are mapped onto $\{1\}\{4\}$.

A \emph{run} of $D=[n]\setminus(V\cup W)$ is a maximal set of consecutive elements of $D$. As $d\ge1$, the components of $C_n[V\cup W]$ and the runs of $D$ alternate around $C_n$; let there be $m$ of each, so $m\le d$. If $VW$ is interlacing, then the elements of $V\cup W$ alternate between $V$ and $W$ around $C_n$, so $VW$ is determined, up to a rotation or reflection of $C_n$, by its \emph{shape}: the cyclic sequence $(s_1,r_1,s_2,r_2,\dots,s_m,r_m)$ of the sizes $s_i\ge1$ of the components and $r_i\ge1$ of the runs, read around $C_n$ and taken up to rotation by whole pairs $(s_i,r_i)$ and reversal. (Exchanging the names of $V$ and $W$ gives the same edge.) Every such cyclic sequence occurs: each $d$-subset $D$ of $[n]$ is the complement of exactly one interlacing edge, so $\SG(2k+d,k)$ has $\binom{n}{d}$ interlacing edges, and shapes correspond to dihedral orbits of interlacing edges. We write a shape as $(s;r)$; then $\sum_i s_i=2k$ and $\sum_i r_i=d$, and we call the shape critical if its edges are critical.

\begin{corollary}\label{cor:mono}
Let $(s;r)$ be an interlacing shape and $1\le i\le m$. If $(s;r)$ is critical, then so is the shape obtained from it by replacing $s_i$ with $s_i+2$.
\end{corollary}

\begin{proof}
Let $VW$ be an edge of the larger shape. Its $i$-th component has $s_i+2\ge3$ elements, so it contains three consecutive elements $x,x+1,x+2$; they alternate between the two ends, and after exchanging the names of $V$ and $W$ we may assume $x,x+2\in V$ and $x+1\in W$. In Lemma~\ref{lem:contract}, a pair of consecutive elements of $V\cup W$, one from each end, is removed. So $V'W'$ is interlacing, its $i$-th component has $s_i$ elements, its other components and its runs are those of $VW$, and its shape is $(s;r)$. Hence $V'W'$ is critical, and so is $VW$ by Lemma~\ref{lem:contract}.
\end{proof}

\begin{corollary}\label{cor:level}
Fix $d\ge1$ and $K\ge2$. Suppose that every interlacing shape with $\sum_i s_i=2K$ is critical, and that every interlacing shape with $\sum_i s_i>2K$ and all $s_i\le2$ is critical. Then every interlacing edge of $\SG(2k+d,k)$ with $k\ge K$ is critical. A shape with all $s_i\le 2$ has $\sum_i s_i\le 2m\le 2d$, so only finitely many shapes have to be checked.
\end{corollary}

\begin{proof}
By induction on $k\ge K$; the case $k=K$ is the first assumption. Let $k>K$ and let $(s;r)$ be a shape with $\sum_i s_i=2k$. If all $s_i\le2$, then $(s;r)$ is critical by the second assumption. Otherwise some $s_i\ge3$, and the shape obtained by replacing $s_i$ with $s_i-2$ has $\sum=2k-2\ge 2K$, so it is critical by induction, and $(s;r)$ is critical by Corollary~\ref{cor:mono}.
\end{proof}

Corollary~\ref{cor:mono} also gives an exact reformulation of the case $d$ of~\cite[Conjecture~1]{ST20}.

\begin{corollary}\label{cor:reform}
Fix $d\ge1$. The case $d$ of~\cite[Conjecture~1]{ST20} holds if and only if the following is true. For every sequence $r=(r_1,\dots,r_m)$ of positive integers with sum $d$, every $p\in\{1,2\}^m$ with $p_1+\dots+p_m$ even, and every $i$, the shape with $s_i=t$ and $s_j=p_j$ for $j\ne i$ is critical for some positive integer $t\equiv p_i\pmod 2$.
\end{corollary}

\begin{proof}
Suppose that the condition holds. For each of the finitely many choices of $r$, $p$ and $i$ fix such a $t$, and let $T$ be the largest of these values. Let $(s;r)$ be a shape with $s_i\ge T$ for some $i$, and let $p_j\in\{1,2\}$ satisfy $p_j\equiv s_j\pmod 2$ for all $j$. Then $p_1+\dots+p_m\equiv 2k\equiv 0\pmod 2$, and the value $t$ fixed for $r$, $p$ and $i$ satisfies $t\le T\le s_i$ and $t\equiv s_i\pmod 2$. Starting from the critical shape with $s_i=t$ and $s_j=p_j$ for $j\ne i$ and applying Corollary~\ref{cor:mono} repeatedly, we see that $(s;r)$ is critical. A shape with all $s_i<T$ has $2k=\sum_i s_i\le m(T-1)\le d(T-1)$. Hence every interlacing edge with $2k>d(T-1)$ is critical. Conversely, if for some $r$, $p$ and $i$ no $t$ works, then these shapes give non-critical interlacing edges for arbitrarily large $k$.
\end{proof}

\section{Schrijver graphs with chromatic number seven to eleven}\label{sec:seven}

\begin{proof}[Proof of Theorem~\ref{thm:seven}]
The \emph{only if} part is~\cite[Theorem~20]{ST20}. For the \emph{if} parts of (i) and (iii) we apply Corollary~\ref{cor:level} with $K=\lfloor d/2\rfloor+1$ for $d\le8$, that is, $K=3$ for $d=5$, $K=4$ for $d=6,7$ and $K=5$ for $d=8$, and with $K=6$ for $d=9$; small shapes (all $s_i\le2$) exist only for $k\le d$. For each $d$ and each level $k$ with $K\le k\le d$ we enumerated the interlacing shapes. We marked a shape as covered if some $s_i\ge3$ and the shape with $s_i-2$ in place of $s_i$ was already known to be critical (Corollary~\ref{cor:mono}), or if an edge of that shape has a regular end (Theorem~\ref{thm:main}). For every other shape we found a proper $(d+1)$-colouring of $\SG(2k+d,k)-VW$ for an edge $VW$ of that shape, and checked it on every edge. The counts are as follows.
\begin{center}
\begin{tabular}{c|c|r|r|r|r}
$d$ & $k$ & shapes & covered by Cor.~\ref{cor:mono} & regular end & colourings\\\hline
$5$ & $3$ & $26$ & $14$ & $0$ & $12$\\
$5$ & $4$ & $57$ & $54$ & $0$ & $3$\\
$5$ & $5$ & $111$ & $110$ & $1$ & $0$\\\hline
$6$ & $4$ & $126$ & $100$ & $0$ & $26$\\
$6$ & $5$ & $280$ & $276$ & $0$ & $4$\\
$6$ & $6$ & $561$ & $560$ & $1$ & $0$\\\hline
$7$ & $4$ & $232$ & $140$ & $0$ & $92$\\
$7$ & $5$ & $600$ & $584$ & $0$ & $16$\\
$7$ & $6$ & $1368$ & $1364$ & $0$ & $4$\\
$7$ & $7$ & $2829$ & $2828$ & $1$ & $0$\\\hline
$8$ & $5$ & $1282$ & $921$ & $0$ & $361$\\
$8$ & $6$ & $3260$ & $3236$ & $0$ & $24$\\
$8$ & $7$ & $7440$ & $7435$ & $0$ & $5$\\
$8$ & $8$ & $15581$ & $15580$ & $1$ & $0$\\\hline
$9$ & $6$ & $7105$ & $7000$ & $0$ & $105$\\
$9$ & $7$ & $17930$ & $17900$ & $0$ & $30$\\
$9$ & $8$ & $41107$ & $41102$ & $0$ & $5$\\
$9$ & $9$ & $87154$ & $87153$ & $1$ & $0$
\end{tabular}
\end{center}
At the level $k=K$, each shape covered by Corollary~\ref{cor:mono} comes, by repeated use of Corollary~\ref{cor:mono}, from a shape at a lower level that has an explicit colouring. At the levels below $K$ the numbers of shapes with an explicit colouring / covered by Corollary~\ref{cor:mono} / found unsatisfiable / undecided are: $d=5$, $k=2$: $7/0/3/0$; $d=6$, $k=2$: $9/0/7/0$; $d=6$, $k=3$: $24/19/7/0$; $d=7$, $k=2$: $10/0/10/0$; $d=7$, $k=3$: $33/22/17/4$; $d=8$, $k=2$: $12/0/17/0$, where the $17$ shapes are not critical by~\cite[Theorem~26]{ST20}, so no SAT search was needed; $d=8$, $k=3$: $45/27/0/54$; $d=8$, $k=4$: $149/187/0/104$, where for $k=3,4$ the SAT searches for the undecided shapes did not finish. At $k=2$ the critical shapes are exactly those given by~\cite[Theorem~26]{ST20}. (All shapes with $k=1$ are critical, as $\SG(d+2,1)=K_{d+2}$; for $d\le8$ they are not needed.) For $d=9$ we did not search for unsatisfiable shapes; the numbers of shapes with an explicit colouring / covered by Corollary~\ref{cor:mono} / neither are $5/0/0$ for $k=1$, $8/5/22$ for $k=2$, $54/30/101$ for $k=3$, $334/227/189$ for $k=4$ and $765/1728/1$ for $k=5$; the $22$ shapes with $k=2$ are not critical by~\cite[Theorem~26]{ST20}. So all assumptions of Corollary~\ref{cor:level} hold, and every interlacing edge with $k\ge K$ is critical. In total the proof relies on $2142$ explicit colourings ($22$ for $d=5$, $63$ for $d=6$, $155$ for $d=7$, $596$ for $d=8$ and $1306$ for $d=9$), each checked on every edge of the graph; for $75$ further shapes with $d=7$, which Corollary~\ref{cor:mono} also covers, we found colourings directly as well.

For the second statement of (iii): at $k=5$ every shape except one is covered by an explicit colouring or by Corollary~\ref{cor:mono}, as the numbers above show. The exception is the shape with $s=(1,1,1,1,1,1,1,1,2)$ and $r=(1,1,1,1,1,1,1,1,1)$, which is the only shape with $d=9$ and $k=5$ in which no two elements of $D$ are consecutive: all nine runs then have length one, and the nine components have $10$ elements in total. We do not know whether its edges are critical.

For (ii): for $d=5$ and $k=2$ the edge joining $\{1,5\}$ and $\{3,7\}$ of $\SG(9,2)$ is not critical by~\cite[Theorem~26]{ST20}. For $d=6,7$ and $k=3$ the edge joining $V=\{1,5,9\}$ and $W=\{3,7,11\}$ of $\SG(12,3)$, respectively $\SG(13,3)$, is not critical: we encoded the existence of a $(d+1)$-colouring of $\SG(2k+d,k)-VW$ as a satisfiability problem in which $V$ and $W$ receive colour $1$ and the vertices of a clique through $V$ that avoids $W$ receive fixed distinct colours. This symmetry breaking is sound, because $V$ and $W$ receive the same colour in every $(d+1)$-colouring of $\SG(2k+d,k)-VW$, as $\chi(\SG(2k+d,k))=d+2$. Both instances are unsatisfiable, and the LRAT proofs produced by CaDiCaL were checked with \texttt{lrat-check}.
\end{proof}

The colourings were found with a SAT solver in two ways. In the first, $V$ and $W$ receive the special colour, every vertex $U$ that meets $D$ may take only the special colour or an element of $U\cap D$, and the other vertices contained in $V\cup W$ may take any colour; this restricted search succeeds within seconds for most shapes. It is unsatisfiable for $15$ of the shapes that we coloured directly (one with $d=5$ and $k=3$, ten with $d=7$ and $k=4$, and four with $d=7$ and $k=5$), so for these shapes no colouring arises from a basic colouring by recolouring vertices contained in $V\cup W$. An unrestricted search found colourings for all of them, taking about $1$ to $12$ minutes for $13$ of them (nine with $d=7$ and $k=4$, four with $d=7$ and $k=5$). For $d\le7$, all shape counts above, and the criticality of every shape, were reproduced by independent programs written from the text. For $d=5$ and $d=6$ these programs decided every dihedral orbit of interlacing edges with $k\le5$, respectively $k\le4$, directly. For $d=7$ they turned each of the $4916$ cases at $4\le k\le7$ covered by Corollary~\ref{cor:mono} into an explicit colouring, by composing a colouring of the smaller shape with the map $\varphi$ of Lemma~\ref{lem:contract}, and checked all of them. The colourings, the unsatisfiable instances, the programs and their logs are in the ancillary files.

For $d=8$, the searches above found colourings for all but $32$ of the shapes that need one ($25$ with $k=5$ and $7$ with $k=6$). For these $32$ shapes we used a third encoding. Each colour is assigned an element of $[n]$, its centre, and every vertex other than $V$ and $W$ that contains at least two centres has to get the colour of one of them; the other vertices may get any colour. So each colour class is a star, that is, its vertices share an element, up to exceptions; in the $32$ colourings found, at most $4\%$ of the vertices do not contain the most frequent element of their class. The centres were chosen at random. All colourings for $d=9$ were found in this way as well; in some of the runs one colour had no centre. The program for this encoding and the logs of its runs are not part of the ancillary files; the colourings are.
All $596$ colourings for $d=8$ and all $1306$ colourings for $d=9$ were checked on every edge by two independent programs, and the rows of the table for $d=8$ and $d=9$ were computed by a program written directly from Corollaries~\ref{cor:mono} and~\ref{cor:level} and Theorem~\ref{thm:main}.

\section{The projective quadrangulations of Kaiser and Stehl\'ik}\label{sec:qgxg}

In this section we prove Theorem~\ref{thm:qgxg}. We follow the conventions of~\cite{KS2}, and we use the numbering of results of the arXiv versions of~\cite{KS17} and~\cite{KS2}. This section does not use the results of Sections~\ref{sec:structure} to~\ref{sec:seven}, and its notation is local: $c_i$ and $d_i$ denote elements of $[n]$ (we do not use $d=n-2k$), $m$ denotes the length of a cycle, a gap is the interval between two consecutive elements of a set $S$ defined below, and the set $D$ and the colouring $f$ of the earlier sections do not appear.

\subsection*{Almost-interlacing pairs}
Arithmetic on $[n]$ is cyclic, $[a,b]=\{a,a+1,\dots,b\}$ is a cyclic interval (wrapping through $n$ when $a>b$), and open intervals are defined similarly. Let $V(n,k)$ be the set of vertices of $\SG(n,k)$. A \emph{pair} $(A,B)$ consists of disjoint $A,B\in V(n,k)$; we write $S=A\cup B$. It is \emph{interlacing} if $A$ and $B$ alternate along $[n]$; as $|A|=|B|$, this means that any two cyclically consecutive elements of $S$ lie in different sets. For cyclically consecutive $x,y\in S$ ($y$ following $x$) we call the open interval $(x,y)$ a \emph{gap} of $S$; it may be empty. Switching $(A,B)$ at $[d,c]$ replaces $A$ and $B$ by $A\triangle([d,c]\cap S)$ and $B\triangle([d,c]\cap S)$.

A \emph{control system} for $(A,B)$ is a sequence $\Pi=((c_1,d_1),\dots,(c_t,d_t))$, $t\ge0$, such that
\begin{enumerate}
\item[(C1)] $1\le c_1<\dots<c_t\le k-1$,
\item[(C2)] $n\ge d_1>\dots>d_t\ge k+1$,
\item[(C3)] $c_i,d_i\notin S$,
\item[(C4)] $|[d_i,c_i]\cap A|=|[d_i,c_i]\cap B|=c_i$ for each $i$.
\end{enumerate}
Let $X(\Pi)=\{c_1,\dots,c_t,d_1,\dots,d_t\}$. Switching along $\Pi$ means switching at all the intervals $[d_i,c_i]$, one after the other; since $S$ does not change, the order is irrelevant. If switching $(A,B)$ along $\Pi$ gives an interlacing pair, then $X(\Pi)$ is an \emph{alternator} in the sense of~\cite[Section~3]{KS2}, and $(A,B)$ is \emph{almost-interlacing}; these pairs are the edges of $\XG(n,k)$. We call $\Pi$ itself an alternator.

\begin{lemma}\label{lem:parity}
A control system $\Pi$ for $(A,B)$ is an alternator if and only if for every gap $(x,y)$ of $S$ the number $|X(\Pi)\cap(x,y)|$ is odd exactly when $x$ and $y$ lie in the same one of $A$, $B$.
\end{lemma}

\begin{proof}
Switching fixes $S$, and $z\in S$ ends up in the set opposite to its original one if and only if $z$ lies in an odd number of the intervals $[d_i,c_i]$. For a gap $(x,y)$ and an index $i$, walking from $x$ to $y$ one enters $[d_i,c_i]$ at $d_i$ and leaves it after $c_i$; since $c_i,d_i\notin S$, exactly one of $x,y$ lies in $[d_i,c_i]$ if and only if $|\{c_i,d_i\}\cap(x,y)|$ is odd. Summing over $i$, $x$ and $y$ end up in different sets if and only if exactly one of the following holds: they started in different sets, or $|X(\Pi)\cap(x,y)|$ is odd. The result is interlacing if and only if this holds for every gap.
\end{proof}

For a pair $(c_i,d_i)$ of a control system, condition (C4) says $|[d_i,n]\cap A|=|[1,c_i]\setminus A|$ and $|[d_i,n]\cap B|=|[1,c_i]\setminus B|$, since $[d_i,c_i]$ is the disjoint union of $[d_i,n]$ and $[1,c_i]$. Both right-hand sides are at least $1$ because $c_i\notin S$, and their sum is $2c_i-|[1,c_i]\cap S|\ge c_i+1$. This gives:

\begin{lemma}\label{lem:profile}
Let $(c_i,d_i)$ be a pair of a control system for $(A,B)$. Then $[d_i,n]$ meets both $A$ and $B$. If $[d_i,n]\cap S$ consists of one element of $A$ and one element of $B$, then $c_i=1$.
\end{lemma}

\subsection*{Four closure lemmas}
In this subsection $k\ge2$. Following~\cite{KS17}, for $A\in V(m-1,k)$ let $\mathrm{core}(A)=A\setminus\{1\}$ if $1\in A$ and $\mathrm{core}(A)=A\setminus\{\max A\}$ otherwise, and let $\cl{A}{m}=\mathrm{core}(A)\cup\{m\}$. For $Y\subseteq[m-2]$ let $g_m(Y)=(Y+1)\cup\{1\}$ if $m-2\in Y$ and $g_m(Y)=(Y+1)\cup\{m\}$ otherwise. By~\cite[Lemma~5]{KS17}, the deletion map $X\mapsto\mathrm{core}(X)-1$ recalled in the introduction restricts to a bijection from the sets of positive $m$-level in $V(m,k)$ onto $V(m-2,k-1)$, with inverse $g_m$. Lemma~\ref{lem:L4} is stated for both $g_n$ and $g_{n-1}$ on both sides, so there we use the formula for $g_{n-1}(Y)$ for every $Y\subseteq[n-2]$; its hypothesis excludes images that are not $k$-sets.

\begin{lemma}\label{lem:L1}
An alternator of a pair in $C_{n-1}$ is an alternator of the same pair in $C_n$, and all its elements $d_i$ are at most $n-1$.
\end{lemma}

\begin{proof}
The element $n$ lies in every interval $[d_i,c_i]$ of $C_n$ and not in $S$, so (C4) and the result of switching are unchanged.
\end{proof}

\begin{lemma}\label{lem:L2}
Let $n\ge 2k+2$. If $(C,B)$ is almost-interlacing in $C_{n-1}$, then $(\cl{C}{n},B)$ is almost-interlacing in $C_n$.
\end{lemma}

\begin{proof}
Let $\Pi$ be an alternator; by Lemma~\ref{lem:L1} we may work in $C_n$. Put $C'=\cl{C}{n}$ and $S'=C'\cup B$; clearly $(C',B)$ is a pair.

If $1\in C$ then $C'=(C\setminus\{1\})\cup\{n\}$: the cyclic order of $S'$ is that of $S$ with $1$ renamed $n$, the two affected gaps change only by the positions $1,n\notin X(\Pi)$, and every $[d_i,c_i]$ contains both $1$ and $n$, so (C4) persists. So $\Pi$ is a $(C',B)$-alternator by Lemma~\ref{lem:parity}.

Let $1\notin C$ and $c^*=\max C$, so $c^*\ge 2k$ and $C'=(C\setminus\{c^*\})\cup\{n\}$. By Lemma~\ref{lem:profile}, no $d_i$ exceeds $c^*$, so $X(\Pi)\cap(c^*,n]=\emptyset$. Hence two consecutive elements of $B$ above $c^*$ would contradict Lemma~\ref{lem:parity}, and $B$ has at most one element $b$ above $c^*$. If there is none, $S'$ arises from $S$ by moving $c^*$ to $n$ without changing the cyclic order, the affected gaps gain or lose only positions in $[c^*,n]$, none of which lies in $X(\Pi)$, and every $[d_i,c_i]$ contains $c^*$ and $n$ (as $d_i<c^*$), so (C4) persists and $\Pi$ is still an alternator.

Suppose $b$ exists. Let $u$ be the predecessor of $c^*$ and $w=\min S$ the successor of $b$ in $S$. The $k-1$ elements of $C\setminus\{c^*\}$ lie in $[2,u]$, so $u\ge 2k-2\ge k-1\ge c_i$ for all $i$, and $X(\Pi)\cap(u,c^*)$ consists of elements $d_i$; by Lemma~\ref{lem:profile} each of them is paired with $c=1$, so there is at most one. Also $1\notin S$, for otherwise $b$ and $w=1$ would be consecutive elements of $B$ with no element of $X(\Pi)$ between them. In $S'$ the cyclic order reads $\dots,u,b,n,w,\dots$, and the only gaps that change are $(u,b)$, $(b,n)$ and $(n,w)=[1,w)$; the gap $(b,n)$ contains no element of $X(\Pi)$.

If $u\in C$, the gap $(u,c^*)$ of $S$ contains exactly one element of $X(\Pi)$, namely $d_1$ with $c_1=1$. Removing the pair $(1,d_1)$ from $\Pi$ gives a control system for $(C',B)$, as the remaining intervals contain $c^*$, $b$ and $n$; it makes the gaps $(u,b)$ and $(b,n)$ even, as required, and flips the parity of $[1,w)$, as required because $n\in C'$ replaces $b\in B$ before $w$.

If $u\in B$, then $X(\Pi)\cap(u,c^*)=\emptyset$. Moreover $\Pi$ has no pair $(c_i,d_i)$ with $c_i=1$: by (C4) such a pair would have $[d_i,n]\cap S=\{c^*,b\}$, that is $d_i\in(u,c^*)$. So $c_1\ge 2$ and $d_1<u$. Adding the pair $(1,c^*)$ gives a control system for $(C',B)$, because $[c^*,1]$ meets $C'$ in $\{n\}$ and $B$ in $\{b\}$, and the old intervals contain $c^*$, $b$ and $n$; it puts one element into the gap $(u,b)$ between two elements of $B$, and flips the parity of $[1,w)$. In both cases Lemma~\ref{lem:parity} completes the proof.
\end{proof}

\begin{lemma}\label{lem:L3}
Let $n\ge 2k+2$, and let $(A,B)$ be almost-interlacing in $C_n$ with $n\in A$, $n-1\notin A\cup B$ and $B\in V(n-2,k)$. Then $(A,\cl{B}{n-1})$ is almost-interlacing in $C_n$.
\end{lemma}

\begin{proof}
Let $\Pi$ be an alternator, $B'=\cl{B}{n-1}$ and $S'=A\cup B'$; $(A,B')$ is a pair. No $d_i$ equals $n$, by (C3), and no $d_i$ equals $n-1$ or lies above the last element of $B$, by Lemma~\ref{lem:profile}. Let $u$ be the predecessor of $n$ in $S$.

If $1\in B$, then $B'=(B\setminus\{1\})\cup\{n-1\}$, and in $S$ the element $n$ is followed by $1$; also $c_1\ge2$ by (C3). Since $A\setminus\{n\}\subseteq[2,u]$ we have $u\ge 2k-2\ge c_i$ for all $i$, so no $c_i$ lies in $(u,n)$. If $u\in A$, the gap $(u,n)$ would need an element $d_i$ with $[d_i,n]\cap B=\emptyset$; hence $u\in B$, so $u\le n-3$ (as $n-2\notin B$), $n-2\notin A$, $X(\Pi)\cap(u,n)=\emptyset$ and $d_1<u$. Add the pair $(1,n-2)$: the interval $[n-2,1]$ meets $A$ in $\{n\}$ and $B'$ in $\{n-1\}$, and the old intervals contain both $1$ and $n-1$. In $S'$ the order near the wrap point is $\dots,u,n-1,n,w',\dots$, where $w'$ is the successor of $1$ in $S$. The gap $(u,n-1)$, between two elements of $B'$, receives $n-2$, the gap $(n-1,n)$ is empty, and the parity of $[1,w')$ is flipped, as required because now $n\in A$ precedes $w'$.

If $1\notin B$, let $b^*=\max B$. An element of $A$ in $(b^*,n)$ would give two consecutive elements of $A$ with an element $d_i$ between them and $[d_i,n]\cap B=\emptyset$; so $u=b^*$ and $X(\Pi)\cap(b^*,n)=\emptyset$. Moving $b^*$ to $n-1$ preserves the cyclic order, the affected gaps gain or lose only positions in $[b^*,n-1]$, none of which lies in $X(\Pi)$, and every $[d_i,c_i]$ contains $b^*$ and $n-1$; so $\Pi$ remains an alternator.
\end{proof}

\begin{corollary}\label{cor:L3}
Let $n\ge 2k+2$. If $(C,Z)$ is almost-interlacing in $C_{n-1}$ and $Z\in V(n-2,k)$, then $(\cl{C}{n},\cl{Z}{n-1})$ is almost-interlacing in $C_n$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:L2}, and then Lemma~\ref{lem:L3} to $(\cl{C}{n},Z)$, noting $n-1\notin\cl{C}{n}$.
\end{proof}

\begin{lemma}\label{lem:L4}
Let $n\ge 2k+2$, let $(P,Q)$ be an almost-interlacing pair of $(k-1)$-sets in $C_{n-2}$, and let $a,b\in\{n-1,n\}$. If $G_1=g_a(Q)$ and $G_2=g_b(P)$ are disjoint elements of $V(n,k)$, then $(G_1,G_2)$ is almost-interlacing in $C_n$.
\end{lemma}

\begin{proof}
Let $\Pi=((c_i,d_i))$ be an alternator of $(P,Q)$, $S=P\cup Q$, $\ell=\max S$ and $h=\min S$, and write $G_1=(Q+1)\cup\{x\}$ and $G_2=(P+1)\cup\{y\}$ with $x\neq y$ in $\{1,n-1,n\}$. By Lemma~\ref{lem:profile} in $C_{n-2}$, every $d_i\le n-4$ and $X(\Pi)\cap(\ell,n-2]=\emptyset$.

The shifted system $\Pi+1=((c_i+1,d_i+1))$ satisfies (C1)--(C3) for $(G_1,G_2)$, and (C4) because $[d_i+1,c_i+1]=([d_i,c_i]+1)\cup\{n,1\}$ contains $x$ and $y$. Let $z_1,z_2$ be $x,y$ ordered along $n-1,n,1$. Then $S'=G_1\cup G_2$ reads $\dots,\ell+1,z_1,z_2,h+1,\dots$, all other gaps are the gaps of $S$ shifted by $1$, the gaps $(\ell+1,z_1)$ and $(z_1,z_2)$ contain no element of $X(\Pi+1)$, and $X(\Pi+1)\cap(z_2,h+1)=(X(\Pi)\cap(\ell,h))+1$. The gap $(z_1,z_2)$ lies between elements of different sets. If $z_1$ and $\ell+1$ lie in different sets, then $z_2$ lies in the set of $\ell+1$, and $\Pi+1$ is an alternator by Lemma~\ref{lem:parity}.

Suppose $z_1$ and $\ell+1$ lie in the same set. We claim $1\notin\{x,y\}$. Otherwise $z_2=1$. If $y=1$, then $b-2\in P$ and $\ell\in Q$; $b=n$ gives $\ell=n-2\in P$, contradicting $\ell\in Q$, while $b=n-1$ gives $n-3\in P$, hence $\ell=n-2\in Q$, and then either $x=1=y$ (if $a=n$) or $x=n-1\in Q+1$ (if $a=n-1$), both impossible. The case $x=1$ is symmetric. Thus $\{z_1,z_2\}=\{n-1,n\}$ and $1\notin S'$; moreover $n-2\notin S$, and $\ell+1\neq n-2$ by independence, so $\ell\le n-4$ and $n-2\notin S'$. Adding $(1,n-2)$ to $\Pi+1$ gives a control system, since $[n-2,1]\cap S'=\{n-1,n\}$ meets each of $G_1,G_2$ once. It puts $n-2$ into the gap $(\ell+1,n-1)$ and flips the parity of $(n,h+1)=[1,h]$, which is what Lemma~\ref{lem:parity} requires.
\end{proof}

\subsection*{The recursion of Kaiser and Stehl\'ik}
Let $EK(n,k)$ be the set of ordered pairs $(A,B)$ such that the black copy of $A$ and the white copy of $B$ are adjacent in $\mathrm{QK}(n,k)$, and let $EB(n,k)$ be the same for the ball $\mathrm{QB}^{\mathrm{black}}(n,k)$ of~\cite[Section~4]{KS17}. Thus $AB$ is an edge of $\QG(n,k)$ if and only if $(A,B)\in EK(n,k)$, and $EK(n,k)$ is symmetric because the antipodal map swaps the colours and keeps the labels. Let $V_0(m,k)$ and $V_+(m,k)$ be the sets of elements of $V(m,k)$ of $m$-level $0$ and at least $1$~\cite[Section~3]{KS17}; recall that $V_0(m,k)=V(m-1,k)$~\cite[Lemma~3]{KS17}.

\begin{lemma}\label{lem:recursion}
\begin{enumerate}
\item $EK(2k+1,k)$ consists of the pairs $(I_j,I_{j\pm1})$, where $I_j=\{j,j+2,\dots,j+2k-2\}$, and $EB(n,1)=EK(n-1,1)\cup\{(\{n\},\{b\}):b\in[n-1]\}$ for $n\ge4$.
\item For $k\ge2$ and $n\ge 2k+2$, $E_1\cup E_2\cup E_4\subseteq EB(n,k)\subseteq E_1\cup E_2\cup E_3\cup E_4$, where
\begin{align*}
E_1&=EK(n-1,k),\qquad E_2=\{(\cl{C}{n},B):(C,B)\in EK(n-1,k)\},\\
E_3&=\{(\cl{C}{n},\cl{Z}{n-1}):(C,Z)\in EK(n-1,k),\ Z\in V_0(n-1,k)\text{ nonsingular}\},\\
E_4&=\{(g_n(Q),g'(P)):(P,Q)\in EB(n-2,k-1)\},
\end{align*}
with $g'(P)=g_n(P)$ for $P\in V_+(n-2,k-1)$ and $g'(P)=g_{n-1}(P)$ otherwise.
\item For $n\ge 2k+2$, $EK(n,k)=EB(n,k)\cup\{(B,A):(A,B)\in EB(n,k)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use from~\cite{KS17} only the steps (B1)--(B9) and (K1)--(K3) of the construction, with the special cases $k=1$ and $n=2k+2$, the relabelling rule of step (B9), and~\cite[Lemmas~9(i) and~13]{KS17}; in particular we do not use~\cite[Lemma~14]{KS17}. We also use two general facts about the operations of~\cite[Section~2]{KS17}: cloning a vertex $v$ adds only faces $\sigma\cup\{v^*\}$ with $v\in\sigma$, so the new vertex $v^*$ is adjacent only to neighbours of $v$ (and to $v$); and contracting an edge $uv$ gives a vertex adjacent exactly to the neighbours of $u$ and of $v$.

Part (1) is the circuit $\mathrm{QK}(2k+1,k)$ and, for $k=1$, the cone over $\mathrm{QK}(n-1,1)$ with apex $\{n\}$. For part (2), let $\mathrm{QB}_1$ be the complex obtained from $\mathrm{QK}(n-1,k)$ by steps (B1)--(B5); then $\mathrm{QB}^{\mathrm{black}}(n,k)$ is the union of $\mathrm{QB}_1$ and the fill-in of steps (B6)--(B9), and every edge lies in one of them. All white labels of $\mathrm{QB}_1$ lie in $V(n-1,k)$, and a black--white edge of $\mathrm{QB}_1$ whose black label lies in $V(n-1,k)$ is an edge of $\mathrm{QK}(n-1,k)$~\cite[Lemma~13]{KS17}; this gives $E_1$. Steps (B1)--(B3) create only black vertices, and after step (B3) every black vertex created in these steps has a label $\cl{C}{n}$ for a black vertex $C$ of $\mathrm{QK}(n-1,k)$, and by the two facts each of its white neighbours is a white neighbour of some black $C'$ of $\mathrm{QK}(n-1,k)$ with $\cl{C'}{n}=\cl{C}{n}$ (for $C\in V_0(n-1,k)$ the temporary clone of $C$ is contracted into the clone of $\cl{C}{n-1}$, and $\cl{(\cl{C}{n-1})}{n}=\cl{C}{n}$); this gives $E_2$. Steps (B4)--(B5) add, for every nonsingular white $Z\in V_0(n-1,k)$, a temporary clone whose black neighbours are clones $\cl{C}{n}$ with $(C,Z)\in EK(n-1,k)$, as no original black vertex is then on the interior boundary~\cite[Lemma~9(i)]{KS17}, and contract it into the white vertex $\cl{Z}{n-1}$; this gives $E_3$. Steps (B6)--(B9) fill the interior with $\mathrm{QB}^{\mathrm{white}}(n-2,k-1)$, the colour-reversed copy of $\mathrm{QB}^{\mathrm{black}}(n-2,k-1)$, relabelled by $g_n$ on black vertices and by $g'$ on white vertices; this gives $E_4$. The special construction for $n=2k+2$ agrees with this description: $V_0(2k+1,k)=\{I_1,I_2\}$ consists of singular sets, $\cl{I_1}{n}=\cl{I_3}{n}$ and $\cl{I_2}{n}=\cl{I_{2k+1}}{n}$. Part (3) is steps (K1)--(K3). The same shapes $E_1,\dots,E_4$ appear in the case analysis of the proof of~\cite[Lemma~14]{KS17}.

It remains to show that the pairs in $E_1$, $E_2$ and $E_4$ all occur. The construction starts from $\mathrm{QK}(n-1,k)$. It adds faces, and it contracts edges that have a temporary clone as one end, where the new vertex keeps the label and all neighbours of the other end. So the edges of $\mathrm{QK}(n-1,k)$ and their labels remain, which gives $E_1$. Let $(C,B)\in EK(n-1,k)$. Steps (B1) and (B2) clone every black vertex, and they replace only black vertices in the interior boundary. So the black copy of $C$ and the white copy of $B$ still form a face of the interior boundary when $C$ is cloned, and the clone is adjacent to the white copy of $B$. The clone has the label $\cl{C}{n}$, or it is contracted in step (B3) into the vertex with this label, and a contraction keeps the neighbours of both vertices. The later steps do not remove edges between original white vertices and black clones. This gives $E_2$. For $n=2k+2$ the clones of $I_3,\dots,I_{2k+1}$ are added in the same way, and two further joins make the clones with the labels $\cl{I_1}{n}=\cl{I_3}{n}$ and $\cl{I_2}{n}=\cl{I_{2k+1}}{n}$ adjacent to the white neighbours of $I_1$ and of $I_2$, respectively. Finally, the whole complex $\mathrm{QB}^{\mathrm{white}}(n-2,k-1)$ is filled in and relabelled, which gives $E_4$.
\end{proof}

\begin{lemma}\label{lem:disj}
Let $k\ge2$ and $n\ge 2k+2$, and assume that the pairs in $EB(n-2,k-1)$ are disjoint. Then for every $(P,Q)\in EB(n-2,k-1)$ the sets $g_n(Q)$ and $g'(P)$ are disjoint elements of $V(n,k)$.
\end{lemma}

\begin{proof}
Put $m=n-2$ and $k'=k-1$. By~\cite[Lemma~5]{KS17}, $g_n$ maps $V(m,k')$ into $V(n,k)$ and $g_{n-1}$ maps $V(m-1,k')=V_0(m,k')$ into $V(n-1,k)\subseteq V(n,k)$. Write $g_n(Q)=(Q+1)\cup\{x\}$ and $g'(P)=(P+1)\cup\{y\}$. From the definitions, $x=1$ if $m\in Q$ and $x=n$ otherwise; $y=1$ if $m\in P$; $y=n$ if $m\notin P$ and $\{1,m-1\}\subseteq P$; and for the remaining $P$, which lie in $V(m-1,k')$, $y=1$ if $m-1\in P$ and $y=n-1$ otherwise. Since $P\cap Q=\emptyset$, the two images are disjoint unless (i) $m\notin P\cup Q$ and $\{1,m-1\}\subseteq P$, or (ii) $P\in V(m-1,k')$ and $m\in Q$.

If $k'=1$, case (i) is impossible, and in case (ii) the black label $P$ differs from $\{m\}$, so $(P,Q)\in EK(m-1,1)$ by Lemma~\ref{lem:recursion}(1) and $m\notin Q$. Let $k'\ge2$ and apply Lemma~\ref{lem:recursion}(2) at level $m$. Black labels in $E_2$ and $E_3$ contain $m$, and black labels in $E_4$ are of the form $g_m(Q')$, so they contain $m$ or both $1$ and $m-1$. In case (ii), $P\subseteq[m-1]$ is independent in $C_{m-1}$, so it is none of these; hence $(P,Q)\in EK(m-1,k')$ and $m\notin Q$, a contradiction. In case (i), $P\notin V(m-1,k')$ and $m\notin P$, so $P=g_m(Q')=(Q'+1)\cup\{1\}$ and $Q=g_a(P')$ for some $(P',Q')\in EB(m-2,k'-1)$ and $a\in\{m-1,m\}$; as $m\notin Q$, the set $Q$ contains $1$ or $m-1$, both of which lie in $P$, contradicting $P\cap Q=\emptyset$.
\end{proof}

\subsection*{Descent, and the equality of the two graphs}

\begin{lemma}\label{lem:descent}
Let $n\ge2k$, and let $(A,B)$ be an almost-interlacing pair in $C_n$.
\begin{enumerate}
\item If $n\notin A\cup B$, then $A,B\in V(n-1,k)$, and $(A,B)$ is almost-interlacing in $C_{n-1}$.
\item If $n\in A$ and $n-1\notin B$, then $n-2\notin A$, and $((A\setminus\{n\})\cup\{n-1\},B)$ is almost-interlacing in $C_{n-1}$.
\item If $k\ge2$, $n\in A$ and $n-1\in B$, then $(\mathrm{core}(A)-1,\mathrm{core}(B)-1)$ is almost-interlacing in $C_{n-2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Pi=((c_i,d_i))$ be an alternator of $(A,B)$, and let $S=A\cup B$. By Lemma~\ref{lem:profile} every interval $[d_i,n]$ meets both $A$ and $B$. If $n=2k$, then $S=[n]$, and only part~(3) applies.

(1) No $d_i$ is equal to $n$. So $1$ and $n-1$ do not lie in the same one of $A$, $B$, since otherwise the gap $(n-1,1)=\{n\}$ would contain an element of $X(\Pi)$ by Lemma~\ref{lem:parity}. Hence $A,B\in V(n-1,k)$. As $n$ lies in every $[d_i,c_i]$ and not in $S$, $\Pi$ is an alternator of $(A,B)$ in $C_{n-1}$.

(2) We have $1,n-1\notin A$, and no $d_i$ lies in $\{n-1,n\}$, because $[d_i,n]$ meets $B$. So $n-2\notin A$, since otherwise the gap $(n-2,n)=\{n-1\}$ would contain an element of $X(\Pi)$. Therefore $C=(A\setminus\{n\})\cup\{n-1\}$ is independent in $C_{n-1}$, and so is $B\subseteq[n-2]$. Replacing $n$ by $n-1$ in $S$ does not change the cyclic order, the gaps lose only positions outside $X(\Pi)$, and the numbers in (C4) do not change. So $\Pi$ is an alternator of $(C,B)$ in $C_{n-1}$.

(3) We have $1,n-1\notin A$ and $n-2,n\notin B$. Let $Q=\mathrm{core}(A)-1$ and $P=\mathrm{core}(B)-1$. Then $Q=(A\setminus\{n\})-1$ and $P=(B\setminus\{z\})-1$, where $z=1$ if $1\in B$ and $z=n-1$ otherwise. These are disjoint $(k-1)$-subsets of $[n-2]$, and $n-2\notin Q$. If $1\in B$, then $P$ contains $n-2$ and neither $1$ nor $n-3$, as $2,n-2\notin B$; otherwise $P\subseteq[n-4]$. So $P$ and $Q$ are independent in $C_{n-2}$.

If $\Pi$ contains a pair $(1,d)$, then $1\notin S$ and $[d,n]\cap S=\{n-1,n\}$ by (C4); we remove this pair, and we replace all other pairs $(c_i,d_i)$ by $(c_i-1,d_i-1)$. Conditions (C1)--(C3) hold for the new system. Condition (C4) holds because every $[d_i,c_i]$ contains $n-1$, $n$ and $1$, so that $A$ and $B$ lose one element each in it. For the parity condition of Lemma~\ref{lem:parity}, let first $1\in B$. Then the gaps of $P\cup Q$ are the shifted gaps of $S$ other than $(n-1,n)$ and $(n,1)$, where $n-2\in P$ takes the place of $1\in B$. Let now $1\notin B$, let $u$ be the predecessor of $n-1$ in $S$ and $w$ the successor of $n$. Then one gap $(u-1,w-1)$ of $P\cup Q$ replaces the gaps $(u,n-1)$, $(n-1,n)$ and $(n,w)$ of $S$, and all other gaps are shifted. The number of elements of $X(\Pi)$ in $(u,n-1)$ is odd if and only if $u\in B$, and the number in $(n,w)$ is odd if and only if $w\in A$. The number for the new gap has the parity of the sum of these two numbers, since a pair $(1,d)$ has $1\in(n,w)$ and $d\in(u,n-1)$. So it is odd if and only if $u$ and $w$ lie in the same one of $A$, $B$, as required.
\end{proof}

\begin{proposition}\label{prop:equal}
For all $k\ge1$ and $n\ge2k+1$, $\QG(n,k)=\XG(n,k)$.
\end{proposition}

\begin{proof}
\emph{Every edge of $\QG(n,k)$ is an edge of $\XG(n,k)$.} We show by induction on $n$, for all $k$ simultaneously, that every pair in $EK(n,k)$, and for $n\ge 2k+2$ every pair in $EB(n,k)$, is an almost-interlacing pair; in particular its two sets are disjoint elements of $V(n,k)$. For $k=1$ this holds because the pairs in question consist of distinct singletons (Lemma~\ref{lem:recursion}(1) and~(3)) and any two distinct singletons interlace. Let $k\ge2$. For $n=2k+1$ the pairs $(I_j,I_{j\pm1})$ interlace. Let $n\ge 2k+2$. Pairs in $E_1$ are almost-interlacing by induction and Lemma~\ref{lem:L1}, pairs in $E_2$ by induction and Lemma~\ref{lem:L2}, and pairs in $E_3$ by induction and Corollary~\ref{cor:L3}. For $(P,Q)\in EB(n-2,k-1)$, the pair $(P,Q)$ is almost-interlacing by induction, so Lemma~\ref{lem:disj} applies, and then Lemma~\ref{lem:L4} applies to $g_n(Q)$ and $g'(P)$. Finally, almost-interlacing is symmetric in the two sets, so Lemma~\ref{lem:recursion}(3) completes the induction. Hence every edge of $\QG(n,k)$ is an edge of $\XG(n,k)$.

\emph{Every edge of $\XG(n,k)$ is an edge of $\QG(n,k)$.} Let $(A,B)$ be an almost-interlacing pair in $C_n$. We show by induction on $n$, for all $k$ simultaneously, that $(A,B)\in EK(n,k)$, and that $(A,B)\in EB(n,k)$ if $n\ge2k+2$ and $n\notin B$. For $n\ge2k+2$ the first statement follows from the second one, because $n$ does not lie in both sets, almost-interlacing is symmetric, and by Lemma~\ref{lem:recursion}(3) $EK(n,k)$ is symmetric and contains $EB(n,k)$. For $n=2k+1$ the graph $\SG(n,k)$ is a cycle with the edges $I_jI_{j+1}$, and the statement is Lemma~\ref{lem:recursion}(1). Let $k=1$ and $n\ge4$. If $A=\{n\}$, the statement is Lemma~\ref{lem:recursion}(1); otherwise $(A,B)\in EK(n-1,1)$ by induction.

Let $k\ge2$, $n\ge2k+2$ and $n\notin B$. If $n\notin A$, then $(A,B)\in EK(n-1,k)=E_1$ by Lemma~\ref{lem:descent}(1) and induction. If $n\in A$ and $n-1\notin B$, let $C=(A\setminus\{n\})\cup\{n-1\}$. Then $(C,B)\in EK(n-1,k)$ by Lemma~\ref{lem:descent}(2) and induction. As $1\notin C$ and $\max C=n-1$, we have $\cl{C}{n}=A$, so $(A,B)\in E_2$. Finally, let $n\in A$ and $n-1\in B$, and let $Q=\mathrm{core}(A)-1$ and $P=\mathrm{core}(B)-1$. By Lemma~\ref{lem:descent}(3), $(P,Q)$ is almost-interlacing in $C_{n-2}$. As $1,n-1\notin A$, we have $n-2\notin Q$. Hence $g_n(Q)=A$, and $(P,Q)\in EB(n-2,k-1)$ by induction, since $n-2\ge2(k-1)+2$. If $1\in B$, then $n-2\in P$, so $P\in V_+(n-2,k-1)$ and $g'(P)=g_n(P)=B$. Otherwise $P\subseteq[n-4]$, so $P\in V(n-3,k-1)=V_0(n-2,k-1)$ and $g'(P)=g_{n-1}(P)=B$. So $(A,B)=(g_n(Q),g'(P))\in E_4$. This completes the induction by Lemma~\ref{lem:recursion}(2).
\end{proof}

\begin{corollary}\label{cor:hom}
For $k\ge2$ and $n\ge2k$ the map $X\mapsto\mathrm{core}(X)-1$ is a homomorphism from $\XG(n,k)$ to $\XG(n-2,k-1)$.
\end{corollary}

\begin{proof}
For $X\in V(n,k)$ the set $\mathrm{core}(X)$ contains neither $1$ nor $n$, and it does not contain both $2$ and $n-1$. So the map takes $V(n,k)$ to $V(n-2,k-1)$ (cf.~\cite[Section~3]{KS17}). Let $(A,B)$ be an almost-interlacing pair in $C_n$. We show by induction on $n$ that the pair $(\mathrm{core}(A)-1,\mathrm{core}(B)-1)$ is almost-interlacing in $C_{n-2}$. If $n\notin A\cup B$, this follows from Lemma~\ref{lem:descent}(1), induction and Lemma~\ref{lem:L1}, which holds for sets with one element as well. Otherwise let $n\in A$, by symmetry. If $n-1\notin B$, we replace $A$ by $(A\setminus\{n\})\cup\{n-1\}$, which has the same core, and use Lemma~\ref{lem:descent}(2), induction and Lemma~\ref{lem:L1}. If $n-1\in B$, the statement is Lemma~\ref{lem:descent}(3).
\end{proof}

\subsection*{Edge-criticality of the almost-interlacing graph}

We also give a self-contained proof of the following statement (cf.~\cite[Theorem~1.1]{KS2}).

\begin{proposition}\label{prop:crit}
Let $k\ge1$ and $n\ge2k$, and let $AB$ be an edge of $\XG(n,k)$. Then $\XG(n,k)-AB$ has a proper colouring with $n-2k+1$ colours.
\end{proposition}

\begin{proof}
We use induction on $n$, for all $k$ simultaneously. For $n=2k$ the graph has only the edge $AB$, and one colour suffices. Let $n\ge2k+1$. We use two facts on an edge $XY$ of $\XG(n,k)$.
\begin{enumerate}
\item[(F1)] If $1,n-1\in X$, then $n\in Y$.
\item[(F2)] $X$ does not contain two elements that are larger than all elements of $Y$. If $1\in X$, then $X$ does not contain any element that is larger than all elements of $Y$.
\end{enumerate}
If (F1) failed, then $n\notin X\cup Y$, and Lemma~\ref{lem:descent}(1) would give $X\in V(n-1,k)$, although $1$ and $n-1$ are adjacent in $C_{n-1}$. If (F2) failed, then $X$ would contain the two largest elements of $X\cup Y$, or the largest one and $1$. By Lemma~\ref{lem:parity} the gap between these two elements contains an element of an alternator of $(X,Y)$. As $|X\cup Y|=2k$, this element is larger than $2k-1\ge k$, so it is some $d_i$. But then $[d_i,n]$ does not meet $Y$, contrary to Lemma~\ref{lem:profile}.

By symmetry we may assume that $n\notin B$.

\smallskip\noindent\emph{Case 1: $n\notin A$.} By Lemma~\ref{lem:descent}(1), $AB$ is an edge of $\XG(n-1,k)$. Let $\gamma$ be a proper colouring of $\XG(n-1,k)-AB$ with $n-2k$ colours. The vertices that contain $n$ get a new colour, the vertices in $V(n-1,k)$ keep their colour, and all other vertices get an arbitrary colour of $\gamma$. By Lemma~\ref{lem:descent}(1), an edge $XY$ with $n\notin X\cup Y$ is an edge of $\XG(n-1,k)$. So this colouring is proper on $\XG(n,k)-AB$.

\smallskip\noindent\emph{Case 2: $n\in A$ and $n-1\notin B$.} For a vertex $X$ with $n-1\notin X$ let $X'=(X\setminus\{n\})\cup\{n-1\}$ if $n\in X$, and $X'=X$ otherwise. By Lemma~\ref{lem:descent}(2), $A'B$ is an edge of $\XG(n-1,k)$. Let $\gamma$ be a proper colouring of $\XG(n-1,k)-A'B$ with $n-2k$ colours. The vertices that contain $n-1$ get a new colour. Any other vertex $X$ gets the colour $\gamma(X')$ if $X'\in V(n-1,k)$, and an arbitrary colour of $\gamma$ otherwise. Let $XY$ be an edge with $n-1\notin X\cup Y$. By Lemma~\ref{lem:descent}(1) and~(2), $X'Y'$ is an edge of $\XG(n-1,k)$. It is the edge $A'B$ only if $XY=AB$, since $n-1\in A'\setminus B$. Hence this colouring is proper on $\XG(n,k)-AB$.

\smallskip\noindent\emph{Case 3: $n\in A$ and $n-1\in B$.} If $k=1$, then $A=\{n\}$ and $B=\{n-1\}$, and we give $\{x\}$ the colour $\min(x,n-1)$. Let $k\ge2$, and let $A_0=\mathrm{core}(A)=A\setminus\{n\}$ and $B_0=\mathrm{core}(B)$. By Lemma~\ref{lem:descent}(3), $A_0-1$ and $B_0-1$ form an edge $e$ of $\XG(n-2,k-1)$.

Suppose first that $1\in B$. Then $n-1\in B_0$. Let $\gamma$ be a proper colouring of $\XG(n-2,k-1)-e$ with $(n-2)-2(k-1)+1=n-2k+1$ colours, and give every vertex $X$ the colour $\gamma(\mathrm{core}(X)-1)$. Let $XY$ be an edge whose ends have the same colour. By Corollary~\ref{cor:hom} we may assume that $\mathrm{core}(X)=A_0$ and $\mathrm{core}(Y)=B_0$. As $n-1\in B_0$ and $n$ is adjacent to $n-1$ on $C_n$, the element of $Y$ outside $B_0$ is $1$, so $Y=B$. Now $1,n-1\in Y$, so $n\in X$ by (F1), and $X=A$.

Suppose now that $1\notin B$. Then $B_0=B\setminus\{n-1\}$. Let $\ell=\max(A_0\cup B_0)$, let $L$ be the one of $A_0$, $B_0$ that contains $\ell$, and let $M$ be the other one. We have $\ell\le n-2$, and $\ell\le n-3$ if $L=B_0$, because $n-2\notin B$. As $A_0-1$ and $B_0-1$ are contained in $[\ell-1]$, repeated application of Lemma~\ref{lem:descent}(1) shows that $e$ is an edge of $\XG(\ell-1,k-1)$. Let $\gamma$ be a proper colouring of $\XG(\ell-1,k-1)-e$ with $(\ell-1)-2(k-1)+1=\ell-2k+2$ colours. In addition we use the new colours $\ell+1,\dots,n-1$. Together these are $n-2k+1$ colours.

If $t=\max\mathrm{core}(X)>\ell$, then $X$ gets the colour $t$; here $t\le n-1$, because $n\notin\mathrm{core}(X)$. Any other vertex $X$ gets the colour $\gamma(\mathrm{core}(X)-1)$ if $\mathrm{core}(X)-1\in V(\ell-1,k-1)$, and an arbitrary colour of $\gamma$ otherwise. Then we change the colours of some vertices of the form $L_x=L\cup\{x\}$ and $M_x=M\cup\{x\}$, where $x=1$ or $x>\ell$; sets of this form that are not vertices are ignored.
\begin{enumerate}
\item[(i)] If $L=A_0$, then $L_1$ and $L_{n-1}$ get the colour $n-1$, and $L_x$ and $M_x$ with $\ell<x\le n-2$ get the colour $x$.
\item[(ii)] If $L=B_0$, then $L_1$ and $L_{n-2}$ get the colour $n-2$, $M_{n-2}$ and $M_{n-1}$ get the colour $n-1$, and $L_x$ and $M_x$ with $\ell<x\le n-3$ get the colour $x$.
\end{enumerate}
Let $XY$ be an edge of $\XG(n,k)$ whose ends have the same colour. We show that $XY=AB$.

Suppose that neither of the two colours was changed. If it is a new colour $t$, then $t\in X\cap Y$, a contradiction. Otherwise $\mathrm{core}(X)-1$ and $\mathrm{core}(Y)-1$ are contained in $[\ell-1]$, and by Corollary~\ref{cor:hom} and Lemma~\ref{lem:descent}(1) they form an edge of $\XG(\ell-1,k-1)$. This edge is $e$, so we may assume that $\mathrm{core}(X)=L$ and $\mathrm{core}(Y)=M$. Let $X=L\cup\{x\}$ and $Y=M\cup\{y\}$; then $x\ne y$, and $y\ne\ell$ because $\ell\in X$. If $y<\ell$, then all elements of $Y$ are smaller than $\ell$, while $X$ contains $\ell$ and also $1$ or an element larger than $\ell$, contrary to (F2). So $y>\ell$. The vertices $L_x$, and the vertices $M_y$ with $y>\ell$, whose colours were not changed are $L_n$, $M_{n-1}$ and $M_n$ in~(i), and $L_{n-1}$, $L_n$ and $M_n$ in~(ii). Hence the edge $XY$ is $L_nM_{n-1}$ in~(i) and $L_{n-1}M_n$ in~(ii). In both cases this is $AB$.

Suppose that the colour of $X$ was changed and the colour $t$ of $Y$ was not. All changed colours are new colours, so $t=\max\mathrm{core}(Y)>\ell$, and $Y$ contains $t$ and also $1$ or an element larger than $t$. As $t\notin X$, we have $X=L_1$ and $t=n-1$ in~(i), and $X=L_1$ and $t=n-2$, or $X=M_{n-2}$ and $t=n-1$, in~(ii). In particular $n-1,n\notin X$. If $t=n-1$, then $n\notin Y$, so $1\in Y$, and (F1) gives $n\in X$, a contradiction. If $t=n-2$, then $X=L_1$, so $1\notin Y$ and $n\in Y$. As $n-1\notin X$, Lemma~\ref{lem:descent}(2) gives $n-2\notin Y$, a contradiction.

Suppose that both colours were changed. Any two of the vertices $L_x$ intersect, because $L\ne\emptyset$, and so do any two of the vertices $M_x$. So we may assume that $X=L_x$ and $Y=M_y$. In~(i) and in~(ii), two such vertices with the same colour have $x=y$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qgxg}]
By Proposition~\ref{prop:equal}, $\QG(n,k)=\XG(n,k)$, so two vertices of $\QG(n,k)$ are adjacent if and only if they form an almost-interlacing pair. By~\cite[Theorem~1]{KS17}, this graph is a quadrangulation of $\RP^{n-2k}$ and has chromatic number $n-2k+2$; for the chromatic number of $\XG(n,k)$ see also~\cite[Section~4]{KS2} and Proposition~\ref{prop:lower} below. By Proposition~\ref{prop:crit} every edge is critical.
\end{proof}

\begin{remark}
Lemmas~\ref{lem:L2} and~\ref{lem:L3} hold for every ordered almost-interlacing pair, and Lemma~\ref{lem:L4} for either choice of $g_n$ or $g_{n-1}$ on each side, provided the images are disjoint elements of $V(n,k)$. So in the proof that every edge of $\QG(n,k)$ is an edge of $\XG(n,k)$ the assignment of colours in Lemma~\ref{lem:recursion}(2) enters only through Lemma~\ref{lem:disj}. In every step of this proof the new pair has the alternator of the old one, shifted by one in Lemma~\ref{lem:L4}, except possibly for one control pair $(c_i,d_i)$ with $c_i=1$. The non-singularity condition in $E_3$ is not needed. By the first half of the proof the pairs in $E_3$ are almost-interlacing, and the second half then shows that $E_3\subseteq E_4$. Hence $EB(n,k)=E_1\cup E_2\cup E_4$ for $k\ge2$ and $n\ge2k+2$. The proof of Proposition~\ref{prop:equal} uses neither~\cite[Lemma~14]{KS17} nor the property (P1) of~\cite{KS17}; so, given the rest of the construction of~\cite{KS17}, it gives another proof that $\QG(n,k)$ is a subgraph of $\SG(n,k)$.
\end{remark}

\begin{remark}
We checked by computer the explicit alternators constructed in Lemmas~\ref{lem:L2}--\ref{lem:L4}, for every original pair and every original alternator, against the definition of~\cite{KS2}, for $2\le k\le 7$ and $2k+2\le n\le 16$. We also implemented the label recursion of Lemma~\ref{lem:recursion}, with $EB(n,k)=E_1\cup E_2\cup E_3\cup E_4$ in part~(2); it reproduces the known properties of $\QG(n,k)$ in small cases (it lies in $\SG(n,k)$, has chromatic number $n-2k+2$ by SAT for small $n$, and satisfies $|E|=2(|V|-1)$ for $n=2k+2$, as a quadrangulation of $\RP^2$ must). The conclusions of Lemma~\ref{lem:disj} hold on it for $n\le17$, and its edge sets coincide with those of $\XG(n,k)$ for $k=2$, $n\le12$; $k=3$, $n\le13$; $k=4$, $n\le17$; and $k=5$, $n\le15$ (for instance, both have $47{,}641$ edges for $(n,k)=(17,4)$). For $48$ pairs $(n,k)$ with $k\le9$ and $n\le20$ we also tested the colouring in the proof of Proposition~\ref{prop:crit} for every edge $AB$ of $\XG(n,k)$. These checks are not used in the proof; the programs are in the ancillary files.
\end{remark}

\subsection*{A direct proof of the lower bound}
The proof of Theorem~\ref{thm:qgxg} takes the chromatic number from~\cite[Theorem~1]{KS17}. In~\cite[Section~4]{KS2} Kaiser and Stehl\'ik deduce $\chi(\XG(n,k))=n-2k+2$ from Stiebitz's theorem on generalised Mycielski graphs. M\"uller and Stehl\'ik~\cite{MS19} gave a discrete proof of that theorem. It uses the version of a lemma of Fan~\cite{Fan52} by Prescott and Su~\cite{PS05}, for triangulated spheres that are built up from hemispheres. We give a direct proof with the same method: chains that follow the recursion of Lemma~\ref{lem:recursion} take the place of the hemispheres, and Fan's counting argument is applied to them.

\begin{proposition}\label{prop:lower}
For all $k\ge1$ and $n\ge2k$ the chromatic number of $\XG(n,k)$ is $n-2k+2$.
\end{proposition}

Together with Proposition~\ref{prop:crit} this shows that every edge of $\XG(n,k)$ is critical, without any use of the theorems of~\cite{KS17} and~\cite{KS2}. By Proposition~\ref{prop:equal} every edge of $\QG(n,k)$ with $n\ge2k+1$ is critical as well, and there only the recursion of Lemma~\ref{lem:recursion} and simple facts on levels and on the maps $g_m$ are taken from~\cite{KS17}.

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
The upper bound holds because $\XG(n,k)$ is a subgraph of $\KG(n,k)$. For $n=2k$ the lower bound holds because $\XG(2k,k)$ has an edge. Now let $n\ge2k+1$. We show that $\XG(n,k)$ has no proper colouring with $n-2k+1$ colours.

\smallskip\noindent\emph{Chains.} A \emph{simplex} is a pair $(a;b)$ of finite sequences $a=(a_1,\dots,a_r)$ and $b=(b_1,\dots,b_s)$ of vertices; we call the $a_i$ black and the $b_j$ white. A \emph{chain} is a finite sum of simplices with coefficients modulo~$2$, where a simplex in which two adjacent entries of $a$ or two adjacent entries of $b$ are equal counts as~$0$. The boundary $\partial(a;b)$ is the sum of all simplices that arise from $(a;b)$ by deleting one entry. This is well defined: if $a_i=a_{i+1}$, then deleting $a_i$ and deleting $a_{i+1}$ give the same simplex, and all other terms are~$0$. Moreover $\partial\partial=0$. Let $\nu(a;b)=(b;a)$. For maps $\alpha$ and $\beta$ on the vertices let $(\alpha;\beta)$ be the map that replaces every black entry $x$ by $\alpha(x)$ and every white entry $x$ by $\beta(x)$. Both maps commute with $\partial$. Let
\begin{align*}
D_1(a;b)&=\sum_{i=1}^r(a_1,\dots,a_i,\alpha(a_i),\dots,\alpha(a_r);\,b),\\
D_2(a;b)&=\sum_{j=1}^s(a;\,b_1,\dots,b_j,\beta(b_j),\dots,\beta(b_s)).
\end{align*}
Both maps are well defined on chains: if two adjacent entries of $(a;b)$ are equal, then two adjacent entries of every term are equal. In $\partial D_1(a;b)$ the simplex that arises from the $i$-th term by deleting $\alpha(a_i)$ is equal to the one that arises from the $(i+1)$-st term by deleting $a_{i+1}$. What remains is $(a;b)+(\alpha(a_1),\dots,\alpha(a_r);b)+D_1\partial(a;b)$. Hence $\partial D_1+D_1\partial=1+(\alpha;1)$, and in the same way $\partial D_2+D_2\partial=1+(1;\beta)$. For a chain $z$ let $P(z)=D_1(z)+D_2((\alpha;1)z)$. Then
\begin{equation}\label{eq:prism}
\partial P(z)=z+(\alpha;\beta)z\qquad\text{if }\partial z=0.
\end{equation}

\smallskip\noindent\emph{The recursion.} Let $O=\{1,3,\dots,2k-1\}$ and $E=\{2,4,\dots,2k\}$. The definitions of $\mathrm{core}$ and of $\cl{A}{m}$ also make sense for sets with one element, and the definition of $g_m$ also for the empty set, which is the only element of $V(n,0)$. As in Lemma~\ref{lem:recursion} let $g'(Y)=g_{n-1}(Y)$ for $Y\in V(n-3,k-1)$ and $g'(Y)=g_n(Y)$ for all other $Y\in V(n-2,k-1)$, and let $G_n(p;q)=(g_n(q);g'(p))$, where $g_n$ and $g'$ are applied to every entry; this map commutes with $\partial$, too. We define chains $H(n,k)$ for $n\ge2k\ge0$, and $Z(n,k)=H(n,k)+\nu H(n,k)$, by
\begin{align*}
H(2k,k)&=(O;\,),\qquad H(1,0)=(\emptyset;\emptyset),\qquad H(n,0)=0\ \text{ for }n\ge2,\\
H(2k+1,k)&=(\cl{E}{2k+1};O)+(O;E)+G_{2k+1}H(2k-1,k-1)\ \text{ for }k\ge1,\\
H(n,k)&=P(Z(n-1,k))+G_nH(n-2,k-1)\ \text{ for }k\ge1\text{ and }n\ge2k+2;
\end{align*}
here $P$ is formed with $\alpha(A)=\cl{A}{n}$, and with $\beta(B)=\cl{B}{n-1}$ for $B\in V(n-2,k)$ and $\beta(B)=B$ for all other $B$.

\smallskip\noindent\emph{The support.} Let $k\ge1$ and $n\ge2k+1$. We show by induction that every simplex $(a;b)$ of $H(n,k)$ has $r,s\ge1$ and $r+s=n-2k+1$, and that for all $i$ and $j$
\begin{enumerate}
\item[(H1)] $a_ib_j$ is an edge of $\XG(n,k)$, and
\item[(H2)] $n\in b_j$ if and only if $\{1,n-1\}\subseteq a_i$.
\end{enumerate}
The graph $\XG(2k+1,k)$ is the cycle $I_1I_2\cdots I_{2k+1}$ of Lemma~\ref{lem:recursion}(1). As $O=I_1$, $E=I_2$ and $\cl{E}{2k+1}=I_{2k+1}$, this proves (H1) for the first two terms of $H(2k+1,k)$, and both conditions in (H2) are false there.

Let $n\ge2k+2$, and let $(a;b)$ be a simplex of $Z(n-1,k)$. By induction, all $a_ib_j$ are edges of $\XG(n-1,k)$. The terms of $P$ have one entry more. Their black entries are of the form $a_i$ or $\alpha(a_i)$ and their white entries of the form $b_j$ or $\beta(b_j)$, and $\beta(b_j)$ occurs only together with entries $\alpha(a_i)$. For $k\ge2$, (H1) therefore holds by Lemmas~\ref{lem:L1} and~\ref{lem:L2} and Corollary~\ref{cor:L3}. For $k=1$ we have $\alpha(a_i)=\{n\}$ and $\beta(b_j)=\{n-1\}$, and (H1) holds because any two different one-element sets are adjacent. Both conditions in (H2) are false: neither $b_j$ nor $\beta(b_j)$ contains $n$; the set $a_i\in V(n-1,k)$ does not contain both $1$ and $n-1$, and $\alpha(a_i)$ contains $n$.

It remains to treat $G_n(p;q)$ for a simplex $(p;q)$ of $H(n-2,k-1)$. If $k=1$, this is $(\{3\};\{2\})$ for $n=3$, and there is no such simplex for $n\ge4$. Let $k\ge2$, let $Y$ be an entry of $p$ and $X$ an entry of $q$. By induction $X\cap Y=\emptyset$, and $n-2\in X$ if and only if $\{1,n-3\}\subseteq Y$. Write $g_n(X)=(X+1)\cup\{x\}$ and $g'(Y)=(Y+1)\cup\{y\}$. If $\{1,n-3\}\subseteq Y$, then $Y\notin V(n-3,k-1)$ and $n-2\notin Y$, so $x=1$ and $y=n$. Otherwise $n-2\notin X$, so $x=n$, and $y\in\{1,n-1\}$. In both cases $x\ne y$. As $X+1$ and $Y+1$ are disjoint subsets of $[2,n-1]$, and $n-1\notin X+1$ in the second case, $g_n(X)$ and $g'(Y)$ are disjoint. Both are elements of $V(n,k)$, as one sees from the definitions; see also~\cite[Lemma~5]{KS17}. So they form an edge of $\XG(n,k)$, by Lemma~\ref{lem:L4} for $n\ge2k+2$, and for $n=2k+1$ because any two disjoint vertices are adjacent on the cycle. Finally, $n\in g'(Y)$ if and only if $\{1,n-3\}\subseteq Y$, that is, if and only if $n-2\in X$; and this holds if and only if $g_n(X)$ contains $1$ and $n-1$. This is (H2).

\smallskip\noindent\emph{The boundary.} We show that $\partial H(n,k)=Z(n-1,k)$ for all $k\ge0$ and $n\ge2k+1$. For $k=0$ this is clear. For $n=2k+1$ and $k\ge1$ we have $\partial H(2k-1,k-1)=(O';\,)+(\,;O')$ by induction, where $O'=\{1,3,\dots,2k-3\}$. As $g_{2k+1}(O')=\cl{E}{2k+1}$ and $g'(O')=g_{2k}(O')=E$, the last term of $H(2k+1,k)$ has the boundary $(\cl{E}{2k+1};\,)+(\,;E)$. If we add the boundaries of the first two terms, we get $(O;\,)+(\,;O)=Z(2k,k)$.

Let $n\ge2k+2$ and $k\ge1$. By induction $\partial Z(n-1,k)=Z(n-2,k)+\nu Z(n-2,k)=0$. So~\eqref{eq:prism} gives
\[
\partial H(n,k)=Z(n-1,k)+(\alpha;\beta)Z(n-1,k)+G_nZ(n-3,k-1),
\]
and we have to show that $(\alpha;\beta)Z(n-1,k)=G_nZ(n-3,k-1)$. Let $\alpha_0$, $\beta_0$ and $g_0'$ be the maps $\alpha$, $\beta$ and $g'$ for $n-1$ in place of $n$. We use that $\cl{(\cl{A}{m})}{m'}=\cl{A}{m'}$ for $m<m'$, and that $\mathrm{core}(g_m(Y))=Y+1$.

For $n\ge2k+3$ every term of $P(Z(n-2,k))$ in the definition of $H(n-1,k)$ has two adjacent entries of the same colour of the form $x,\alpha_0(x)$ or $x,\beta_0(x)$ with $x\in V(n-2,k)$. Both $\alpha$ and $\beta$ map these two entries to the same set, $\cl{x}{n}$ and $\cl{x}{n-1}$, respectively; note that $\alpha_0(x)$ contains $n-1$, so $\beta(\alpha_0(x))=\alpha_0(x)=\cl{x}{n-1}$. Therefore $(\alpha;\beta)$ maps these terms and their images under $\nu$ to~$0$. For $n=2k+2$ the first two terms of $H(2k+1,k)$ and their images under $\nu$ are mapped to $(\cl{E}{n};\cl{O}{n-1})$ and $(\cl{O}{n};\cl{E}{n-1})$, each of them twice, so their sum is~$0$.

There remain the terms $G_{n-1}(p;q)=(g_{n-1}(q);g_0'(p))$ with a simplex $(p;q)$ of $H(n-3,k-1)$, and their images under $\nu$. Let $Y\in V(n-3,k-1)$, and let $Y'$ be $g_{n-1}(Y)$ or $g_0'(Y)$. Then $\mathrm{core}(Y')=Y+1$, so $\alpha(Y')=(Y+1)\cup\{n\}=g_n(Y)$. We also have $\beta(Y')=g_{n-1}(Y)=g'(Y)$. This is clear if $Y'=g_{n-1}(Y)$, because this set contains $n-1$ or both $1$ and $n-2$ and is therefore not in $V(n-2,k)$. Otherwise $Y\in V(n-4,k-1)$ and $Y'=g_{n-2}(Y)\in V(n-2,k)$, so $\beta(Y')=(Y+1)\cup\{n-1\}$, and this is $g_{n-1}(Y)$ because $n-3\notin Y$. Hence $(\alpha;\beta)$ maps $G_{n-1}(p;q)$ to $G_n(p;q)$, and $\nu G_{n-1}(p;q)$ to $G_n(q;p)$. The sum over all $(p;q)$ is $G_nZ(n-3,k-1)$.

\smallskip\noindent\emph{The count.} Suppose that $\XG(n,k)$ has a proper colouring $c$ with the colours $1,\dots,n-2k+1$. By Lemma~\ref{lem:L1}, which also holds for $k=1$, it is also proper on $\XG(m,k)$ for $2k\le m\le n$. Give an entry $x$ of a simplex the sign $(-1)^{c(x)}$ if it is black, and $-(-1)^{c(x)}$ if it is white. Let $f(a;b)=1$ if all entries of $(a;b)$ have different colours and the signs in the order of the colours are $+,-,+,\dots$, and let $f(a;b)=0$ otherwise. This extends to a linear map on chains with values modulo~$2$. If $r+s\ge2$ and no black entry of $(a;b)$ has the same colour as a white one, then
\begin{equation}\label{eq:fan}
f(\partial(a;b))=f(a;b)+f(b;a).
\end{equation}
To see this, suppose first that the colours are different and the signs alternate. Then the right-hand side is $1$, and there is exactly one entry whose deletion gives signs that alternate and begin with $+$: the last entry if the signs of $(a;b)$ begin with $+$, and the first one otherwise. In all other cases the right-hand side is $0$. If deleting an entry $x$ gives a simplex with $f=1$, then either $x$ and exactly one other entry have the same colour, and hence the same sign, or the colours are different and $x$ and one of its neighbours in the order of the colours have the same sign. In both cases there are exactly two such entries, so the left-hand side is $0$ as well.

By (H1) we can apply~\eqref{eq:fan} to every simplex of $H(m,k)$ with $2k+1\le m\le n$. So
\[
f(Z(m,k))=f(H(m,k))+f(\nu H(m,k))=f(\partial H(m,k))=f(Z(m-1,k)).
\]
As $f(Z(2k,k))=f(O;\,)+f(\,;O)=1$, it follows that $f(Z(n,k))=1$. Thus $Z(n,k)$ has a simplex $(a;b)$ whose $n-2k+1$ entries have different colours and signs that alternate and begin with~$+$. As there are only $n-2k+1$ colours, the entry with colour $i$ has the sign $(-1)^{i-1}$, so it is white. Hence all entries are white. This contradicts $r,s\ge1$.
\end{proof}

\section{An ordered version of Schrijver's theorem}\label{sec:ordered}

In this section we prove Theorem~\ref{thm:ordered}. Of the earlier sections we only use the definition of $\XG(n,k)$ from Section~\ref{sec:qgxg}, and only from Proposition~\ref{prop:lgxg} on. The notation is local again; in particular $t=n-2k+2$, and $\lambda$ denotes a labelling of sign vectors.

\subsection*{The graph \texorpdfstring{$\LG(n,k)$}{LG(n,k)}}
Let $n\ge2k\ge2$. For disjoint $k$-subsets $A$ and $B$ of $[n]$ with $\min A<\min B$ we write $A\to B$ if every two elements $b<b'$ of $B$ with no element of $A\cup B$ strictly between them satisfy $b>\max A$. In words, no two elements of $B$ are neighbours in $A\cup B$ before the last element of $A$. The graph $\LG(n,k)$ has the same vertices as $\SG(n,k)$, and $A$ and $B$ are adjacent if $A\to B$ or $B\to A$. We call a $k$-subset of $[n]$ \emph{stable} if it contains no two cyclically consecutive elements, that is, if it is a vertex of $\SG(n,k)$.

Read $A\cup B$ in increasing order and write a letter $\mathtt A$ or $\mathtt B$ for each element. Then $A\to B$ holds if and only if the word has the form
\begin{equation}\label{eq:word}
\mathtt A^{a_1}\mathtt B\,\mathtt A^{a_2}\mathtt B\cdots\mathtt A^{a_m}\mathtt B\,\mathtt B^{\,k-m},\qquad a_1,\dots,a_m\ge1,\quad a_1+\dots+a_m=k ;
\end{equation}
the last letter is $\mathtt B$ by Lemma~\ref{lem:lgmax} below. For $k=1$ the graph $\LG(n,1)$ is complete. For $k=2$ we have $\{a_1<a_2\}\to\{b_1<b_2\}$ if and only if the four elements are different, $a_1<b_1$ and $a_2<b_2$. So two disjoint vertices of $\LG(n,2)$ are adjacent unless one is nested in the other, that is, $a_1<b_1<b_2<a_2$ or $b_1<a_1<a_2<b_2$. Interlacing pairs are adjacent in $\LG(n,k)$ for every $k$; the graph with only these edges has chromatic number $\lceil n/k\rceil$~\cite{LPSV}. For $k=1$ and for $n\le2k+1$ the graphs $\LG(n,k)$ and $\SG(n,k)$ are equal. In all other cases $\LG(n,k)$ has fewer edges; for example, $\{1,5,7,\dots,2k+1\}$ and $\{2,4,\dots,2k\}$ are adjacent in $\SG(n,k)$ but not in $\LG(n,k)$.

It is convenient to use a slightly larger graph. Let $P(n,k)$ be the set of $k$-subsets of $[n]$ without two consecutive integers, and let $\LP(n,k)$ be the graph on $P(n,k)$ in which $A$ and $B$ are adjacent if $A\to B$ or $B\to A$. For $k\ge2$ the vertices of $\LG(n,k)$ are the elements of $P(n,k)$ that do not contain both $1$ and $n$; for $k=1$ the two graphs are equal.

\begin{lemma}\label{lem:lgmax}
If $A\to B$, then $\max(A\cup B)\in B$.
\end{lemma}

\begin{proof}
Suppose that $\max A>\max B$. Then all elements of $B$ are smaller than $\max A$, so by the definition of $A\to B$ there is an element of $A$ between any two consecutive elements of $B$. There is also one before $\min B$ and one after $\max B$. So $|A|\ge k+1$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:lgisolated}
For $k\ge2$, every element of $P(n,k)$ that contains $1$ and $n$ is an isolated vertex of $\LP(n,k)$. Hence $\LP(n,k)$ and $\LG(n,k)$ have the same edges and the same chromatic number.
\end{lemma}

\begin{proof}
Let $1,n\in A$ and suppose that $A$ and $B$ are adjacent. As $\min(A\cup B)=1\in A$, we have $A\to B$, but $\max(A\cup B)=n\in A$, contrary to Lemma~\ref{lem:lgmax}. The second statement follows because $\LG(n,k)$ has at least one vertex, for example $\{1,3,\dots,2k-1\}$.
\end{proof}

\subsection*{The chromatic number}
For $X\in\{+,-,0\}^n$ let $X^+$ and $X^-$ be the sets of positions with sign $+$ and $-$. We write $X\le Y$ if $X^+\subseteq Y^+$ and $X^-\subseteq Y^-$, and $X<Y$ if also $X\ne Y$. Let $X\ne0$. If we delete the zeros of $X$, the remaining signs form maximal runs of equal signs; the sets of positions of these runs are the \emph{blocks} of $X$, numbered from left to right. Let $\alt(X)$ be the number of blocks and $s(X)$ the sign of the first one.

\begin{lemma}\label{lem:lgkey}
Let $X\le Y$, $s(X)=+$, $s(Y)=-$ and $\alt(X),\alt(Y)\ge2k-1$. Let $A$ consist of exactly one element from each of the blocks $1,3,\dots,2k-1$ of $X$, and let $B$ consist of exactly one element from each of the blocks $1,3,\dots,2k-1$ of $Y$. Then $A$ and $B$ are disjoint elements of $P(n,k)$, and $B\to A$.
\end{lemma}

\begin{proof}
Two blocks with the same sign are separated by a block with the other sign, so $A,B\in P(n,k)$. As $A\subseteq X^+\subseteq Y^+$ and $B\subseteq Y^-$, the two sets are disjoint. The first block of $Y$ is negative and lies before all elements of $Y^+$, so $\min B<\min A$.

Let $a<a'$ be elements of $A$ with no element of $A\cup B$ strictly between them, and suppose that $a<\max B$. The elements $a$ and $a'$ lie in different positive blocks of $X$, so there is an $x\in X^-\subseteq Y^-$ with $a<x<a'$. As $\min B<a<\max B$ and $a\notin B$, there are consecutive elements $b<b'$ of $B$ with $b<a<b'$. They lie in the blocks $2j-1$ and $2j+1$ of $Y$ for some $j$, so $a\in Y^+$ lies in block $2j$. Then $x>a$, which is in $Y^-$, lies in block $2j+1$ or a later one, and $a'>x$, which is in $Y^+$, lies in block $2j+2$ or a later one. So $a<b'<a'$, which contradicts the choice of $a$ and $a'$.
\end{proof}

We use the lemmas of Tucker and Fan in the following form; see~\cite{Matousek,Ziegler} for the first one and~\cite{Fan52,Chen17} for the second one, in particular~\cite[Lemma~5]{Chen17}.

\begin{lemma}[Tucker; Fan]\label{lem:tuckerfan}
Let $\lambda\colon\{+,-,0\}^n\setminus\{0\}\to\{\pm1,\dots,\pm m\}$ satisfy $\lambda(-X)=-\lambda(X)$ for all $X$, and $\lambda(X)\ne-\lambda(Y)$ whenever $X\le Y$. Then $m\ge n$. Moreover, there is a chain $X_1<X_2<\dots<X_n$ whose set of labels is $\{j_1,-j_2,j_3,\dots,(-1)^{n-1}j_n\}$ for some integers $1\le j_1<j_2<\dots<j_n\le m$.
\end{lemma}

Let $c$ be a proper colouring of $\LP(n,k)$ with positive integers, and let $T$ be its largest colour. If $\alt(X)\ge2k-1$, let $v(X)$ be the set of the first elements of the blocks $1,3,\dots,2k-1$ of $X$. Then $v(X)\in P(n,k)$ and $v(-X)=v(X)$. We define
\begin{equation}\label{eq:lglabel}
\lambda(X)=\begin{cases}s(X)\,\alt(X)&\text{if }\alt(X)\le2k-2,\\ s(X)\,\bigl(2k-2+c(v(X))\bigr)&\text{if }\alt(X)\ge2k-1.\end{cases}
\end{equation}
Then $\lambda(-X)=-\lambda(X)$, and all labels are among $\pm1,\dots,\pm(2k-2+T)$.

\begin{lemma}\label{lem:lglabel}
If $X\le Y$, then $\lambda(X)\ne-\lambda(Y)$.
\end{lemma}

\begin{proof}
Suppose that $\lambda(X)=-\lambda(Y)$. Then $s(X)\ne s(Y)$, and we may assume that $s(X)=+$ and $s(Y)=-$; otherwise we replace $X$ and $Y$ by $-X$ and $-Y$.

If $\alt(X),\alt(Y)\le2k-2$, then $\alt(X)=\alt(Y)$. The first block of $Y$ is negative and lies before all elements of $X^+$, in particular before the first element of the first block of $X$. So an element of the first block of $Y$ followed by one element of each block of $X$ gives $\alt(X)+1$ positions of $Y$ with alternating signs, and $\alt(Y)\ge\alt(X)+1$, a contradiction.

If exactly one of $\alt(X)$ and $\alt(Y)$ is at most $2k-2$, then one label has absolute value at most $2k-2$ and the other one has absolute value at least $2k-1$, a contradiction.

If $\alt(X),\alt(Y)\ge2k-1$, then $c(v(X))=c(v(Y))$. But $v(X)$ and $v(Y)$ are adjacent in $\LP(n,k)$ by Lemma~\ref{lem:lgkey}, a contradiction.
\end{proof}

By Lemma~\ref{lem:tuckerfan} we have $2k-2+T\ge n$, that is, $T\ge n-2k+2$. As $\LG(n,k)$ is a subgraph of $\KG(n,k)$, this and Lemma~\ref{lem:lgisolated} give $\chi(\LG(n,k))=n-2k+2$, which is the first part of Theorem~\ref{thm:ordered}.

Combinatorial proofs of Schrijver's theorem were given by Ziegler~\cite{Ziegler} and Meunier~\cite{Meunier11}. In Meunier's proof, which uses Tucker's lemma, a sign vector with many sign changes is mapped to a stable set with the smallest colour among all those that are contained in its positive or its negative part. The labelling~\eqref{eq:lglabel} is similar, but it uses a fixed set, which is chosen greedily from left to right; this set has no two consecutive elements, but it may contain both $1$ and $n$. Stable sets that are formed from one alternating sequence of positions are also used in the proofs of~\cite[Theorem~9(ii)]{Daneshpajouh} and~\cite[Theorem~3.5]{Haviv}, and a greedy choice already occurs in~\cite[p.~457]{Schrijver}. What is new here is Lemma~\ref{lem:lgkey}: only pairs with $A\to B$ have to be edges.

\begin{remark}\label{rem:lgconverse}
Every edge of $\LP(n,k)$ occurs in our proof of the first part of Theorem~\ref{thm:ordered}: if $A\to B$, then there are $X\le Y$ with $s(X)=+$, $s(Y)=-$, $\alt(X),\alt(Y)\ge2k-1$, $v(X)=B$ and $v(Y)=A$. To see this, choose an integer strictly between every two elements of $A$ that are neighbours in $A\cup B$, which exists because $A\in P(n,k)$, and let $G_A$ be the set of these integers. Define $G_B$ in the same way for $B$. By the definition of $A\to B$, all elements of $G_B$ are larger than $\max A$. Let $X^+=B$, $X^-=\{a\in A:a>\min B\}\cup G_B$, $Y^+=B\cup G_A$ and $Y^-=A\cup G_B$. Then $X\le Y$, $s(X)=+$ and $s(Y)=-$. Between two consecutive elements of $B$ there is an element of $X^-$, and between two consecutive elements of $A$ there is an element of $Y^+$, so both vectors have at least $2k-1$ blocks. As $X^+=B$, we have $v(X)=B$, and as all elements of $G_B$ are larger than $\max A$, we have $v(Y)=A$. It does not follow that every edge is critical; see the end of this section.
\end{remark}

\subsection*{Multicoloured subgraphs and the circular chromatic number}
\begin{proposition}\label{prop:zigzag}
Let $n\ge2k\ge2$ and $t=n-2k+2$, and let $c$ be a proper colouring of $\LG(n,k)$ with positive integers. Then there are vertices $w_1,\dots,w_t$ of $\LG(n,k)$ with $c(w_1)<c(w_2)<\dots<c(w_t)$ such that $w_i$ and $w_j$ are adjacent whenever $i-j$ is odd.
\end{proposition}

So for every proper colouring, $\LG(n,k)$ contains a complete bipartite subgraph with parts of sizes $\lceil t/2\rceil$ and $\lfloor t/2\rfloor$ whose $t$ vertices have different colours. For $\KG(n,k)$ this was proved by Fan~\cite{Fan82}, and for $\SG(n,k)$ it is a case of the zig-zag theorem of Simonyi and Tardos~\cite{ST06}. For the graph with vertex set $P(n,k)$ in which all disjoint sets are adjacent see~\cite[Theorem~7]{Chen17}.

\begin{proof}
For $k\ge2$ we give the vertices of $\LP(n,k)$ that contain $1$ and $n$ the colour $1$. These vertices are isolated by Lemma~\ref{lem:lgisolated}, so $c$ is then a proper colouring of $\LP(n,k)$, and we define $\lambda$ by~\eqref{eq:lglabel}. By Lemma~\ref{lem:lglabel} there is a chain as in the second part of Lemma~\ref{lem:tuckerfan}. Let $Z_i$ be its member with the label $(-1)^{i-1}j_i$. As the $j_i$ are increasing positive integers, $j_i\ge i$.

Let $i\ge2k-1$. Then $|\lambda(Z_i)|\ge2k-1$, so $\alt(Z_i)\ge2k-1$ and $j_i=2k-2+c(v(Z_i))$. Moreover $s(Z_i)$ is the sign of $(-1)^{i-1}$. For $1\le i\le t$ let $w_i=v(Z_{2k-2+i})$; this is possible because $2k-2+t=n$. Then $c(w_i)=j_{2k-2+i}-(2k-2)$ increases strictly with $i$. If $i-j$ is odd, then $Z_{2k-2+i}$ and $Z_{2k-2+j}$ have first blocks with opposite signs. They are comparable, because they belong to a chain. By Lemma~\ref{lem:lgkey}, applied to them or to their negatives, $w_i$ and $w_j$ are adjacent in $\LP(n,k)$. As $t\ge2$, no $w_i$ is isolated, so all $w_i$ are vertices of $\LG(n,k)$ by Lemma~\ref{lem:lgisolated}.
\end{proof}

The \emph{circular chromatic number} of a graph is the least real number $r$ for which there is a map $f$ from the vertices to $[0,r)$ with $1\le|f(u)-f(v)|\le r-1$ for every edge $uv$; it is at most the chromatic number. The \emph{local chromatic number} is the least integer $\ell$ for which there is a proper colouring in which the closed neighbourhood of every vertex has at most $\ell$ colours. As in~\cite{ST06}, Proposition~\ref{prop:zigzag} has two consequences.

\begin{corollary}\label{cor:lgcirc}
\begin{enumerate}
\item The local chromatic number of $\LG(n,k)$ is at least $\lceil t/2\rceil+1$, where $t=n-2k+2$.
\item If $n$ is even, then the circular chromatic number of $\LG(n,k)$ is $n-2k+2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) In every proper colouring, a vertex $w_i$ with $i$ even has the neighbours $w_1,w_3,\dots$, which have $\lceil t/2\rceil$ different colours, all different from the colour of $w_i$.

(2) Now $t$ is even. Suppose that there is a map $f$ as in the definition with $r<t$. Then $c(v)=\lfloor f(v)\rfloor+1$ is a proper colouring with colours in $\{1,\dots,t\}$, so $c(w_i)=i$ for the vertices $w_1,\dots,w_t$ of Proposition~\ref{prop:zigzag}. For $i<t$ the vertices $w_i$ and $w_{i+1}$ are adjacent and $f(w_i)<i\le f(w_{i+1})$, so $f(w_{i+1})-f(w_i)\ge1$. Hence $f(w_t)-f(w_1)\ge t-1$. As $t-1$ is odd, $w_1$ and $w_t$ are adjacent, so $f(w_t)-f(w_1)\le r-1<t-1$, a contradiction.
\end{proof}

This completes the proof of Theorem~\ref{thm:ordered}. For $\KG(n,k)$ and $\SG(n,k)$ the first statement of Corollary~\ref{cor:lgcirc} is~\cite[Theorem~1]{ST06}, and the second one was proved by Meunier~\cite{Meunier05} and by Simonyi and Tardos~\cite{ST06}. For $\KG(n,k)$ the condition that $n$ is even is not needed, as Chen~\cite{Chen11} proved. For $\LG(n,k)$ and $\SG(n,k)$ it cannot be dropped: for $k\ge2$ the graph $\LG(2k+1,k)=\SG(2k+1,k)$ is a cycle of length $2k+1$, whose circular chromatic number is $2+1/k<3$.

\subsection*{The edges of \texorpdfstring{$\LG(n,k)$}{LG(n,k)}}
\begin{proposition}\label{prop:lgcount}
The number of edges of $\LG(n,k)$ is
\[
\sum_{r=0}^{k-1}\binom{k-1}{r}\binom{n-2r}{2k}.
\]
For fixed $k$ and $n\to\infty$, the number of edges of $\LG(n,k)$ divided by the number of edges of $\SG(n,k)$ tends to $2^k/\binom{2k}{k}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:lgisolated} we may count the edges of $\LP(n,k)$. Every edge is of the form $A\to B$ for exactly one order of its ends, because $A$ contains $\min(A\cup B)$. If $A\to B$, then $A\cup B$ has a word~\eqref{eq:word}. Let $r=k-m$. There are $\binom{k-1}{k-r-1}=\binom{k-1}{r}$ such words for each $r$. In a word with parameter $r$, there are $r$ pairs of neighbours $\mathtt{AA}$ and $r$ pairs of neighbours $\mathtt{BB}$. Conversely, a word~\eqref{eq:word} and a $2k$-subset $S$ of $[n]$ give an edge $A\to B$ of $\LP(n,k)$ with $A\cup B=S$ if and only if between any two equal neighbouring letters there is an element of $[n]\setminus S$. If we delete one such element for each of these $2r$ pairs, we see that the number of these sets $S$ is $\binom{n-2r}{2k}$.

For fixed $k$ the sum is $2^{k-1}\binom n{2k}(1+o(1))$. Only $O(n^{2k-1})$ of the $\frac12\binom{2k}{k}\binom{n}{2k}$ pairs of disjoint $k$-subsets of $[n]$ contain a set that is not stable, so $\SG(n,k)$ has $\frac12\binom{2k}k\binom n{2k}(1+o(1))$ edges.
\end{proof}

For $k=2,3,4$ the limit is $2/3$, $2/5$ and $8/35$.

\begin{proposition}\label{prop:lgxg}
For all $n\ge2k\ge2$ the graphs $\LG(n,k)$ and $\XG(n,k)$ have the same number of edges, and their common edges are exactly the interlacing pairs.
\end{proposition}

\begin{proof}
Let $AB$ be an edge of $\XG(n,k)$, and let $((c_1,d_1),\dots,(c_h,d_h))$ be an alternator of $(A,B)$ in the sense of Section~\ref{sec:qgxg}, so (C1)--(C4) hold and switching along it gives an interlacing pair. Put $S=A\cup B$ and $I_i=[d_i,c_i]$ (cyclic intervals, as in Section~\ref{sec:qgxg}), and let $p_i=|S\cap[1,c_i]|$ and $q_i=|S\cap[d_i,n]|$. As $c_i\notin S$, we have $p_i\le c_i-1$, and $p_i+q_i=2c_i$.

\emph{Common edges.} Interlacing pairs are edges of both graphs. Suppose that $AB$ is an edge of both graphs that is not interlacing; let $A\to B$. By~\eqref{eq:word} the last two elements $x<y$ of $S$ are both in $B$. After the switches they are in different sets, so some $I_i$ contains exactly one of them. As $c_i<k\le2k-1\le x$, this means that $x<d_i<y$. So $q_i=1$ and $2c_i=p_i+q_i\le c_i$, a contradiction.

\emph{Number of edges.} We first show that $(A,B)$ has exactly one alternator with the additional property that $d_i+1\in S$ for all $i$. There are $2k-2c_i\ge2$ elements of $S$ between $c_i$ and $d_i$, and $q_i\ge c_i+1\ge2$. So $d_i$ lies between two consecutive elements $x<y$ of $S$, and $x\ge c_i+(2k-2c_i)\ge k+1$. For $i<j$ we have $p_j-p_i\le c_j-c_i-1$, because $c_j\notin S$, and hence $q_j-q_i\ge2(c_j-c_i)-(c_j-c_i-1)\ge2$. So different $d_i$ lie between different pairs of consecutive elements of $S$. Now let $x<y$ be any two consecutive elements of $S$ with $x\ge k$. The switch at $I_i$ moves exactly one of them if and only if $x<d_i<y$, and this holds for at most one $i$. After all switches $x$ and $y$ are in different sets. So there is a $d_i$ between $x$ and $y$ if and only if $x$ and $y$ are in the same one of the sets $A$ and $B$. This means that $A$ and $B$ determine the pairs $x<y$ between which the $d_i$ lie. Replacing $d_i$ by $y-1$ does not change $I_i\cap S$, so we may assume that $d_i=y-1$. Then $c_i$ is determined too, because $2c-|S\cap[1,c]|$ increases strictly with $c$ and is equal to $q_i$ for $c=c_i$.

If we delete the $2h$ elements $c_i$ and $d_i$ from $[n]$ and renumber the others, then $S$ becomes a $2k$-subset $S'$ of $[n-2h]$. Conversely, let $1\le c_1<\dots<c_h\le k-1$, and let $S'$ be a $2k$-subset of $[n-2h]$. We insert new elements such that they get the numbers $c_1,\dots,c_h$, write $S$ for the set that $S'$ becomes, and define $p_i\le c_i-1$ as above. The numbers $q_i=2c_i-p_i\le2k-2$ satisfy $q_j-q_i\ge2$ for $i<j$ as above. We insert $d_i$ directly before the $q_i$-th element of $S$ from the end. There are $2k-2c_i\ge2$ elements of $S$ between $c_i$ and this place, so $d_i\ge k+1$ and the numbers $c_i$ do not change. Now switch the interlacing pair on $S$ at $I_1,\dots,I_h$; let $A$ and $B$ be the new sets. As $I_1\subset\dots\subset I_h$ and each $I_i\cap S$ consists of $2c_i$ cyclically consecutive elements of $S$, each $I_i$ contains $c_i$ elements of $A$ and $c_i$ elements of $B$. In particular $|A|=|B|=k$. Two cyclically neighbouring elements of $S$ are in the same one of the sets $A$ and $B$ only if some $c_i$ or $d_i$ lies between them, so $A$ and $B$ are vertices of $\SG(n,k)$. Hence $AB$ is an edge of $\XG(n,k)$ with the alternator $((c_i,d_i))$, and $d_i+1\in S$ for all $i$. The places of the $d_i$ and the switches are forced, so the two constructions are inverse to each other.

So $\XG(n,k)$ has exactly $\binom{k-1}{h}\binom{n-2h}{2k}$ edges whose alternator with $d_i+1\in S$ for all $i$ has $h$ pairs, and the sum over $h$ is the number in Proposition~\ref{prop:lgcount}.
\end{proof}

So the limit in Proposition~\ref{prop:lgcount} is the same for $\XG(n,k)$; for $k=2$ this is~\cite[Proposition~1.2]{KS1}. For $(n,k)=(6,2)$ the rotation $x\mapsto x+2$ maps $\LG(n,k)$ to $\XG(n,k)$. For all other $(n,k)$ with $k\ge2$ and $2k+2\le n\le12$ we checked by computer that the two graphs have different degree sequences, so they are not isomorphic.

As $\SG(n,k)$ is vertex-critical and $\LG(n,k)$ is a spanning subgraph with the same chromatic number, $\LG(n,k)$ is vertex-critical too. For $k\le3$ it is also edge-critical. This is clear for $k=1$.

\begin{proposition}\label{prop:lgpairs}
Every edge of $\LG(n,2)$ is critical, for every $n\ge4$.
\end{proposition}

\begin{proof}
Let $\{o,a\}\to\{b,h\}$ with $o<b$ and $a<h$. If a vertex contains an element smaller than $o$ or larger than $h$, we give it one of these elements as its colour. The vertex $\{o,h\}$, if there is one, is not adjacent to any vertex contained in $[o,h]$, so it can get any colour. So we may assume that $o=1$ and $h=n$, and we need a colouring of $\LG(n,2)$ with $n-3$ colours in which $A=\{1,a\}$ and $B=\{b,n\}$ are the only adjacent vertices with the same colour. Two vertices are not adjacent if they have a common element or one is nested in the other. The map $x\mapsto n+1-x$ is an automorphism of $\LG(n,2)$.

\emph{Case 1: $b<a$.} First let $b=2$. The colours are $3,\dots,n-1$. The vertex $B$ gets the colour $a$, a vertex that contains $a$ gets the colour $a$, and any other vertex gets one of its elements in $\{3,\dots,n-1\}$. A vertex $\{i,a\}$ with $i\ge3$ or $\{a,j\}$ with $j<n$ is nested in $B$, and $\{2,a\}$ and $\{a,n\}$ intersect $B$. Therefore $A$ is the only vertex with colour $a$ that is adjacent to $B$. The case $a=n-1$ follows by symmetry.

Now let $b\ge3$ and $a\le n-2$. The colours are the elements of $[n]$ other than $1$, $b$ and $n$. The vertices $\{1,b\}$, $\{1,n-1\}$ and $\{b,n-1\}$ get the colour $n-1$. The vertices $B$ and $\{1,a\}$, the vertices $\{i,a\}$ with $i\ge b$ and the vertices $\{a,j\}$ with $j\le n-2$ get the colour $a$. A vertex $\{i,j\}$ with $i<j$ that is not on this list gets the colour $i$ if $i\notin\{1,b\}$ and $j\in\{a,b,n-1,n\}$, and the colour $j$ otherwise. All vertices with a colour $t\notin\{a,n-1\}$ contain $t$, and any two of the three vertices with colour $n-1$ intersect. The vertices with colour $a$ other than $B$ contain $a$, and except for $A$ they intersect $B$ or are nested in $B$.

\emph{Case 2: $a<b$.} Then $a\ge3$ and $b\le n-2$. The colours are the elements of $[n]$ other than $1,a,b,n$, and one additional colour. The additional colour is given to
\[
\{1,a\},\ \{b,n\},\ \{a,b\},\ \{1,b\};
\]
the colour $2$ is given to $\{2,a\}$, $\{2,n\}$, $\{a,n\}$ and $\{a,n-1\}$, and the colour $n-1$ to $\{1,n-1\}$, $\{b,n-1\}$, $\{2,b\}$ and $\{2,n-1\}$; here sets that are not vertices are ignored. Any other vertex contains an element outside $\{1,2,a,b,n-1,n\}$ and gets such an element as its colour. In each of the three lists any two sets except $A$ and $B$ intersect or are nested.
\end{proof}

\begin{proposition}\label{prop:lgtriples}
Every edge of $\LG(n,3)$ is critical, for every $n\ge6$.
\end{proposition}

\begin{proof}
The proof is computer-assisted. Let $A\to B$ be an edge of $\LG(n,3)$ with the word~\eqref{eq:word}, and let $r=3-m$. Between any two elements of $A\cup B$ that are neighbours in $A\cup B$ and lie in the same one of the sets $A$ and $B$ there is an element of $[n]$ outside $A\cup B$. We choose one such element for each of these $2r$ pairs, and we choose $\max B-1$ if $\max B$ is in the pair. If $r=0$ and $\max B-1\notin A$, we also choose $\max B-1$. Let $N$ be the set of the chosen elements, and let $T=A\cup B\cup N$. Then $|T|\le10$.

A vertex that is not contained in $T$ gets one of its elements outside $T$ as its colour. These are $n-|T|$ colours. We need a colouring of the vertices contained in $T$ with $|T|-5$ further colours in which $A$ and $B$ are the only adjacent vertices with the same colour; then we have $n-5$ colours in total. No vertex contains both of the last two elements of $T$, because these are $\max B-1$ and $\max B$. We number the elements of $T$ in increasing order. Whether two sets are adjacent depends only on the order of their elements. Hence it is enough to colour all $3$-subsets of $\{1,\dots,|T|\}$ that do not contain both of the last two elements, where $X$ and $Y$ are adjacent if $X\to Y$ or $Y\to X$. There are five cases, given by the word and, if $r=0$, by the choice of $N$. With $\mathtt-$ for the elements of $N$ they are
\[
\mathtt{A{-}A{-}AB{-}B{-}B},\quad \mathtt{A{-}ABAB{-}B},\quad \mathtt{ABA{-}AB{-}B},\quad \mathtt{ABABAB},\quad \mathtt{ABABA{-}B},
\]
and we need $5$, $3$, $3$, $1$ and $2$ colours, respectively. We found such colourings of the $112$, $50$, $50$, $16$ and $30$ sets with a SAT solver and checked them with a separate program. They are in part~10 of the ancillary files.
\end{proof}

For $k=4$ this is not true in general. For all $n\le12$ and $k\ge2$, and for every edge $e$ of $\LG(n,k)$, we searched by computer for a proper colouring of $\LG(n,k)-e$ with $n-2k+1$ colours. We found one in all cases except one: for the edge $e$ between $\{1,3,5,7\}$ and $\{2,8,10,12\}$ of $\LG(12,4)$ there is none. By Theorem~\ref{thm:ordered}, both ends of $e$ would have the same colour in such a colouring. We identified them, and the SAT solver CaDiCaL proved that the resulting graph has no proper colouring with $5$ colours; its proof was checked by a separate program. So $\LG(n,k)$ is edge-critical for all $n\le12$ except for $(n,k)=(12,4)$. The graph $\LG(12,4)-e$ is edge-critical; it has $632$ edges, one less than $\XG(12,4)$. The programs, the colourings and the logs are in part~10 of the ancillary files.

For $n=2k+2$ the edges $AB$ of $\LG(n,k)$ that are not interlacing are the $k-1$ edges between $\{1,3,\dots,2k-1\}$ and the sets $\{2,4,\dots,2k+2\}\setminus\{2i\}$ with $1\le i\le k-1$. The graph $\LG(8,3)$ occurs, up to a rotation, at the end of the proof of~\cite[Theorem~27]{ST20}, where Simonyi and Tardos show that it has no proper $3$-colouring.

\section{Remarks}\label{sec:remarks}

\subsection*{The basic colouring by maxima}
Only the regularity of $V$ is used above. If $W$ is also regular, there are no singletons, so by Remark~\ref{rem:max} the element $\max(U\cap D)$ is never blocked and $f$ is exactly the colouring of~\cite[Theorem~23]{ST20}. If $W$ is not regular, the colouring $U\mapsto\max(U\cap D)$ combined with their recolouring may fail. In Example~\ref{ex:sg93} the vertex $Y=\{2,7,9\}$ is recoloured with $5$ (in the notation of~\cite{ST20}, $a=6<b=7$). But $U=\{1,3,5\}$ is disjoint from $Y$ and $\max(U\cap D)=5$. In our colouring $5$ is blocked for $U$, and $U$ receives $3$. For this edge another rotation that puts $1$ into $V$ avoids the problem.

A better choice of labelling does not remove the need for this flexibility. For the edge with $V=\{1,4,7,10,13,16\}$ and $W=\{2,6,8,12,14,18\}$ of $\SG(18,6)$ we have $D=\{3,5,9,11,15,17\}$, and there are $9$ special edges other than $\{V,W\}$. Let $\prec$ be any of the $6!=720$ linear orders of $D$ (they include the orders induced by all rotations and reflections), and give every vertex $U$ meeting $D$ the $\prec$-largest element of $U\cap D$. A computer check shows that some special edge then has the following property: for each of its two ends $Z$ and each $c\in D$, some vertex disjoint from $Z$ has colour $c$. Hence no colouring obtained from such a basic colouring by recolouring special vertices with elements of $D$ has $VW$ as its only monochromatic edge.

\subsection*{Computations}
Theorems~\ref{thm:main}, \ref{thm:five} and~\ref{thm:six} were also checked by computer. We checked the colouring $f$ of Section~\ref{sec:colouring} for every dihedral orbit of edges with a regular end in all graphs $\SG(n,k)$ with $2k<n\le 3k$ and $n\le 27$. Independent SAT searches covered small cases of all three theorems, and every colouring found was checked. These computations are not used in the proofs of Theorems~\ref{thm:main}--\ref{thm:six}. The ranges of the runs are listed in part~8 of the README of the ancillary files, and the programs and logs are in parts~1--6.

The computations for Theorem~\ref{thm:seven} are described in Section~\ref{sec:seven}. Lemma~\ref{lem:contract} was also checked by computer: for every edge of $\SG(n,k)$ with $n\le12$, both orders of its ends and every admissible $x$, the map $\varphi$ is a homomorphism and $VW$ is the only edge mapped onto $V'W'$. An independent program confirmed this for $n\le14$.

\subsection*{Interlacing edges}
By~\cite[Theorem~24]{ST20} and Theorems~\ref{thm:main}, \ref{thm:five}, \ref{thm:six} and~\ref{thm:seven}, Conjecture~1 of~\cite{ST20} remains open only for $d\ge10$, and there only for interlacing edges whose ends are both non-regular; \cite[Proposition~21]{ST20}, Lemma~\ref{lem:several} (which contains Lemma~\ref{lem:one}) and Theorems~\ref{thm:long} and~\ref{thm:runwalk} settle some of these, and Corollary~\ref{cor:long} settles all those without two consecutive elements of $D$ once $k>d(d+1)/2$. In general two elements of $D$ may be consecutive; then the types of Section~\ref{sec:structure} are not defined, and the counting of Section~\ref{sec:proof} applies only in the situation of Theorem~\ref{thm:runwalk}. In fact basic colourings alone cannot handle all interlacing edges whose ends are both non-regular, even when there is only one special edge other than $\{V,W\}$; this is why the colouring of Lemma~\ref{lem:twotwo} is not basic. In $\SG(12,4)$ let $V=\{1,3,7,9\}$ and $W=\{2,4,8,10\}$, so $VW$ is interlacing, neither end is regular, and $D=\{5,6,11,12\}$. The only special edge other than $\{V,W\}$ is $\{X,Y\}$ with $X=\{1,3,8,10\}$ and $Y=\{2,4,7,9\}$. For each end $Z$ and each $c\in D$ there is a vertex $U$ disjoint from $Z$ with $U\cap D=\{c\}$; for instance, for $Z=Y$ take $\{1,3,5,8\}$, $\{1,3,6,8\}$, $\{1,3,8,11\}$ and $\{3,8,10,12\}$, and for $Z=X$ take $\{2,5,7,9\}$, $\{2,4,6,9\}$, $\{2,4,7,11\}$ and $\{2,4,7,12\}$. Any such $U$ must receive colour $c$ in a colouring in which every vertex meeting $D$ gets a colour from $U\cap D$, so neither $X$ nor $Y$ can be recoloured. (The second hypothesis of Lemma~\ref{lem:one} fails here, since every element of $D$ has a neighbour in $D$.) Nevertheless $VW$ is critical by Lemma~\ref{lem:twotwo}, with $a=5$, $X=\{1,3,8,10\}$, $S^*=\{1,4,8,10\}$ and $U_a=\{2,5,7,9\}$; a $5$-colouring of $\SG(12,4)-VW$ found earlier by a SAT solver is also given in the ancillary files.

\subsection*{Thresholds}
By~\cite[Theorems~24 and~26]{ST20} and Theorems~\ref{thm:five}, \ref{thm:six} and~\ref{thm:seven}, the least thresholds in~\cite[Conjecture~1]{ST20} are $k_2=k_3=0$, $k_4=k_5=2$ and $k_6=k_7=3$, and $2\le k_8\le4$ and $2\le k_9\le5$.

\begin{conjecture}\label{conj:threshold}
For every $d\ge4$ and every $k\ge\lfloor d/2\rfloor+2$, every interlacing edge of $\SG(2k+d,k)$ is critical. Equivalently, $k_d\le\lfloor d/2\rfloor+1$ for every $d\ge4$.
\end{conjecture}

By Theorems~\ref{thm:six} and~\ref{thm:seven}, Conjecture~\ref{conj:threshold} holds for $4\le d\le9$. In earlier versions of this note we conjectured that $k_d=\lfloor d/2\rfloor$ for every $d\ge4$. This holds for $4\le d\le7$, and we do not know whether it holds for $d\ge8$. The earlier conjecture is equivalent to the following statement: for every $k\ge2$, every interlacing edge of $\SG(n,k)$ with $n<4k$ is critical, and some interlacing edge of $\SG(4k,k)$ and of $\SG(4k+1,k)$ is not critical. The equivalence holds because $k>\lfloor d/2\rfloor$ means $2k>d$, that is, $n<4k$, and $k=\lfloor d/2\rfloor$ means $n\in\{4k,4k+1\}$; moreover $d\ge4$ and $k=\lfloor d/2\rfloor$ give $k\ge2$, and for $d\le3$ the first part holds by~\cite[Theorem~24]{ST20} and Theorem~\ref{thm:five} (and trivially for $d\le1$). In all known cases a witness for the second part is the edge joining $\{1,5,\dots,4k-3\}$ and $\{3,7,\dots,4k-1\}$. It is not critical for $k=2$ and all $n\ge8$ by~\cite[Theorem~26]{ST20}, and for $k=3$ and $n\in\{12,13\}$ by Section~\ref{sec:seven}. For $\SG(16,4)$ (so $d=8$ and $k=4$), a SAT search of about $40$ minutes found no $9$-colouring of the graph minus this edge, but we have no proof. By Theorem~\ref{thm:seven}(i), $k_8=4$ holds if and only if some interlacing edge of $\SG(16,4)$ is not critical, and this edge is the natural candidate. For the first part, the case $k=5$ and $n=19$ (so $d=9$) is open only for the shape left open in Theorem~\ref{thm:seven}(iii). For such an edge $VW$ we searched for $10$-colourings of $\SG(19,5)-VW$ of the form with centres described at the end of Section~\ref{sec:seven}. With ten centres, at most two of them in $V\cup W$, and with nine centres, at most one of them in $V\cup W$, the SAT solver reports that there is none. We did not check these answers independently, the runs are not part of the ancillary files, and colourings of another form are not excluded, so we have no proof either way. If these edges are not critical, then $k_9=5$, and $k_d=\lfloor d/2\rfloor$ fails for $d=9$.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{99}
\bibitem{AS25} N.~Alm\'asi and G.~Simonyi, Alternating odd cycles and orientations of Kneser-like graphs, arXiv:2508.18487 (2025).
\bibitem{BGT} J.~Bar\'at, A.~Gy\'arf\'as and G.~T\'oth, Monochromatic spanning trees and matchings in ordered complete graphs, \emph{J.\ Graph Theory} 105 (2024), 523--541; numbering of results follows arXiv:2210.10135v2.
\bibitem{Chen11} P.-A.~Chen, A new coloring theorem of Kneser graphs, \emph{J.\ Combin.\ Theory Ser.\ A} 118 (2011), 1062--1071.
\bibitem{Chen17} P.-A.~Chen, On the chromatic number of almost $s$-stable Kneser graphs, arXiv:1711.06621v1.
\bibitem{Daneshpajouh} H.~R.~Daneshpajouh, On the chromatic number of stable Kneser hypergraphs: Verifying the conjecture for new families, arXiv:2509.22026v2.
\bibitem{Fan52} K.~Fan, A generalization of Tucker's combinatorial lemma with topological applications, \emph{Ann.\ of Math.\ (2)} 56 (1952), 431--437.
\bibitem{Fan82} K.~Fan, Evenly distributed subsets of $S^n$ and a combinatorial application, \emph{Pacific J.\ Math.} 98 (1982), 323--325.
\bibitem{GT97} J.~Gimbel and C.~Thomassen, Coloring graphs with fixed genus and girth, \emph{Trans.\ Amer.\ Math.\ Soc.} 349 (1997), 4555--4564.
\bibitem{Haviv} I.~Haviv, The complexity of finding fair independent sets in cycles, \emph{Comput.\ Complexity} 31 (2022), Paper No.~14; numbering of results follows arXiv:2011.01770v3.
\bibitem{HN} P.~Hell and J.~Ne\v{s}et\v{r}il, \emph{Graphs and Homomorphisms}, Oxford Lecture Series in Mathematics and its Applications 28, Oxford University Press, 2004.
\bibitem{KS1} T.~Kaiser and M.~Stehl\'ik, Edge-critical subgraphs of Schrijver graphs, \emph{J.\ Combin.\ Theory Ser.\ B} 144 (2020), 191--196; numbering of results follows arXiv:1910.07866.
\bibitem{KS17} T.~Kaiser and M.~Stehl\'ik, Schrijver graphs and projective quadrangulations, in: \emph{A Journey Through Discrete Mathematics}, Springer, 2017, 505--526; numbering of results follows arXiv:1604.01582v1.
\bibitem{KS2} T.~Kaiser and M.~Stehl\'ik, Edge-critical subgraphs of Schrijver graphs II: The general case, \emph{J.\ Combin.\ Theory Ser.\ B} 152 (2022), 453--482; numbering of results follows arXiv:2007.09204v1.
\bibitem{KSowr} T.~Kaiser (joint with M.~Stehl\'ik), Critical subgraphs of Schrijver graphs, in: Graph Theory, \emph{Oberwolfach Rep.} 16 (2019), no.~1, 27--28; doi:10.4171/OWR/2019/1.
\bibitem{LPSV} B.~Litjens, S.~Polak, B.~Sevenster and L.~Vena, On the circular chromatic number of a subgraph of the Kneser graph, arXiv:1803.04342v2.
\bibitem{Lovasz} L.~Lov\'asz, Kneser's conjecture, chromatic number, and homotopy, \emph{J.\ Combin.\ Theory Ser.\ A} 25 (1978), 319--324.
\bibitem{Matousek} J.~Matou\v{s}ek, A combinatorial proof of Kneser's conjecture, \emph{Combinatorica} 24 (2004), 163--170.
\bibitem{Meunier05} F.~Meunier, A topological lower bound for the circular chromatic number of Schrijver graphs, \emph{J.\ Graph Theory} 49 (2005), 257--261.
\bibitem{Meunier11} F.~Meunier, The chromatic number of almost stable Kneser hypergraphs, \emph{J.\ Combin.\ Theory Ser.\ A} 118 (2011), 1820--1828; arXiv:0912.4748.
\bibitem{MS19} T.~M\"uller and M.~Stehl\'ik, Generalised Mycielski graphs and the Borsuk--Ulam theorem, \emph{Electron.\ J.\ Combin.} 26(4) (2019), Paper No.~4.8; arXiv:1710.01072.
\bibitem{PS05} T.~Prescott and F.~E.~Su, A constructive proof of Ky Fan's generalization of Tucker's lemma, \emph{J.\ Combin.\ Theory Ser.\ A} 111 (2005), 257--265.
\bibitem{Schrijver} A.~Schrijver, Vertex-critical subgraphs of Kneser graphs, \emph{Nieuw Arch.\ Wisk.\ (3)} 26 (1978), 454--461.
\bibitem{Stahl} S.~Stahl, $n$-tuple colorings and associated graphs, \emph{J.\ Combin.\ Theory Ser.\ B} 20 (1976), 185--203.
\bibitem{ST06} G.~Simonyi and G.~Tardos, Local chromatic number, Ky Fan's theorem, and circular colorings, \emph{Combinatorica} 26 (2006), 587--626; numbering of results follows arXiv:math/0407075.
\bibitem{ST20} G.~Simonyi and G.~Tardos, On $4$-chromatic Schrijver graphs: their structure, non-$3$-colorability, and critical edges, \emph{Acta Math.\ Hungar.} 161 (2020), no.~2, 583--617; numbering of results follows arXiv:1912.03724v1.
\bibitem{Ziegler} G.~M.~Ziegler, Generalized Kneser coloring theorems with combinatorial proofs, \emph{Invent.\ Math.} 147 (2002), 671--691.
\end{thebibliography}
\end{document}